\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=237mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Independent inverse trees of a single polynomial]{Independent inverse trees and joint orbit visits\\ for a single unicritical polynomial}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.independent-inverse-trees-orbit-visits}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Independent inverse trees and joint orbit visits for a single unicritical polynomial},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, XIIIb}}
\begin{document}
\begin{abstract}
For $x^d+c$ over $\mathbb Q(\mu_d)$ let $R_d(c)$ be the largest
number of targets $c-s$, $1\le s\le c$ integral, whose inverse
trees give the full product of iterated cyclic wreath groups at
every depth. Kummer theory gives $R_d(c)\le\pi(c)+1$. Under rational
$abc$ we prove $\liminf_{c\to\infty}R_d(c)/\pi(c)\ge
1-O((\log d)/d)$ in large degrees. For each $d\ge3$, the same
hypothesis gives $R_d(c)\gg_d\pi(c)$ for almost all coefficients,
and for every sufficiently large coefficient assuming also
Elliott--Halberstam for prime moduli. A truncated height inequality
on products of marked lines gives $R_d(c)\gg_{d,\theta}c^\theta$
for $0<\theta<\theta_d$, where
$\theta_d-1/2+(d-3/2)\log\theta_d=0$ and
$\theta_2=0.68741126\ldots$. We also treat rational and prescribed
shifts. Unconditionally we certify $55$ trees through depth $64$
in degree $1009$, giving relative upper density below
$2\cdot10^{-249}$ for joint positive-time visits among primes
congruent to one modulo $1009$.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, XIIIb}{Independent inverse trees of a single polynomial}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
How many targets of one polynomial have independent inverse trees?
A prime forcing the expected extension of one tree may already
have ramified in another. We seek a single set of rational targets
giving the full product at every level, starting with the first.
For integer shifts the first-level rank suggests the scale $\pi(c)$.
Theorem~\ref{rCmain} approaches this scale with relative loss
$O((\log d)/d)$ under rational $abc$, taking the limit in $c$ first.
Theorem~\ref{rCtheta} also treats degree two under a product height
hypothesis. Its other cases improve the exponents for integer shifts
in small degrees under $abc$ alone. Both choose one family for the entire tower.
The elementary construction of Theorem~\ref{thm:forest} retains
explicit exponents in small degrees and leads to a deterministic
algorithm in Corollary~\ref{cor:deterministicforest}.

\subsection*{Relation to earlier and concurrent work}
The function-field bound on intersection degree in~\cite[Theorem~1.4]{BDGHT} allows a
nontrivial common finite subfield. A finite-index assertion as
in~\cite[Theorem~1.14]{DH} for compositions allows a defect already in the first quotient.
Prescribing the entire product at every level excludes both
possibilities for our selected trees over the cyclotomic base.
For a single quadratic tree, Stoll~\cite{Stoll} obtains a
second-iterate criterion for a class of rational parameters.
Theorem~\ref{thm:quadreduce} concerns several moving targets,
and distinguishes a fixed-depth conclusion from its conditional
extension to all depths.
The fixed-point method for prime densities in an inverse
tree is classical. See Jones~\cite{JonesSurvey} for the
Chebotarev argument. The finite certificate in
degree $1009$ establishes a product through depth $64$ for
$55$ targets and suffices for the stated upper density. It does
not require a passage to an infinite product.

The rational $abc$ input is kept explicit here.
For the scope of the formal results reported by OpenAI see
\cite{Scope383}. We do not rely on a verification of the
specialization to this argument.

Theorem~\ref{thm:rat} changes the height problem by allowing
rational shifts of bounded height. Prime denominators separate
the first level, while the variable numerators permit averaging
at each later level. Theorem~\ref{thm:prescribed} instead fixes
the shifts before varying the coefficient. Its effective
exceptional range follows from the hyperelliptic and
superelliptic bounds of B\'erczes, Evertse and Gy\H ory
\cite{BEG} after isolating simple factors of the orbit
polynomials. These arguments concern disjointness for a single
map at many basepoints, with the role of the coefficient
different in each theorem.

Section~\ref{sec:tail} treats the order of the quantifiers in
the coefficient and the depth. In the quadratic case we use
a surface version of the truncated inequality of Vojta~\cite{Vo},
the subject of the December preprint~\cite{OAIV}. The parallel
announcement by Alp\"oge reporting assistance from Claude is
summarized in~\cite{Alp}. We state the required inequality as
an input and do not assume that either release verifies its
application here. For squarefree primitive divisors and dynamical
portraits of a fixed rational map see Ghioca, Nguyen and
Tucker~\cite{GNT}. Here the polynomial and the targets vary together
and a witness must avoid the earlier or simultaneous visits to
all the other targets.

\subsection{Proof strategy and dependencies}
Section~\ref{sec:forest} uses either rational $abc$ or a specified
height estimate. We bound the total logarithmic contribution of
primes shared by pairs of shifts. Selection with one shift per
large prime factor leaves many targets with small losses at all
levels. Section~\ref{sec:primes} uses this group calculation to
count primes. Only its quantitative estimate requires Dedekind GRH.
Section~\ref{sec:alg} makes the selection deterministic and gives
an explicit conditional family. Section~\ref{sec:finite} removes
both height inputs for growing finite depths by a congruence
construction, for prescribed shifts by integral-point bounds,
and for an explicit example by a matrix of power
residue characters. Lemma~\ref{lem:frattini} gives an independence
criterion for different degrees and depths. In prime-power
degree it also decides maximality of each tree. The density
argument there only needs
qualitative Chebotarev at one finite level.
Section~\ref{rCsec} combines an unconditional mean estimate for
prime translates with selection by disjoint sets of interfering
shifts. Corollary~\ref{rCsmoothtranslate} gives a separate
consequence for smooth numbers. Its proof also handles a
multiplicity obstruction in degree three.

\section{Many independent inverse trees of one polynomial}
\label{sec:forest}
Fix $d\ge3$, let $c$ be a positive
integer and put
\[
 f(X)=X^d+c,\qquad K=\mathbb Q(\mu_d),\qquad \beta_s=c-s
 \quad(1\le s\le c).
\]
The depth-$n$ inverse tree of $\beta_s$ records the solutions of
$f^j(X)=\beta_s$ for $0\le j\le n$, with $f^j$ denoting iteration.
Write $W_{d,0}=1$ and
$W_{d,n}=C_d^{\,d^{n-1}}\rtimes W_{d,n-1}$, where $C_d$ is cyclic of
order $d$ acting regularly and the preceding group permutes the vertices
at depth $n-1$. For a set $S$ of shifts let $L_n(S)$ be the splitting
field over $K$ of $\prod_{s\in S}(f^n(X)-\beta_s)$.

All trees in this family are regular and disjoint as sets of
algebraic vertices. Indeed $f^m(0)\ge c>\beta_s$ for $m\ge1$,
so no target is a forward critical value. Also $f^m(\beta_t)\ge c$
for $m\ge1$. A common vertex at two different depths would force
a forward relation between the corresponding targets. At the same
depth a common vertex forces equality of the targets.

We consider two alternative inputs for coprime positive sums $a+b=z$.
The first is rational $abc$ in its usual form
$z\ll_\epsilon\operatorname{rad}(abz)^{1+\epsilon}$ for each
$\epsilon>0$. The second is the following estimate on primes of low
multiplicity, with $v_q(q)=1$ and natural logarithms,
\begin{equation}\label{eq:forestdef}
 \log z\le O(1)+\gamma^{-1}\!
 \sum_{\substack{q\ge5\ {\rm prime}\\1\le v_q(abz)\le3}}\log q,
 \qquad \gamma=7187/112500 .
\end{equation}
Precisely, under the spectral and local hypotheses of the companion
paper~\cite[Theorem~1.3]{I}, one may take $77\log 2$ for the
absolute additive constant. In fact that bound reads
\[
 z<2^{77}\left(\prod_{\substack{q\ge5\\1\le v_q(abz)\le3}}
 q^{4-v_q(abz)}\right)^\eta,\qquad
 \eta=\frac1{8(0.10729-1/12)}.
\]
Each exponent in the product is at most three, and
$3\eta=112500/7187$. We use \eqref{eq:forestdef} as a separate
hypothesis, with no inference from Beal's assertion about three
perfect powers.

\begin{theorem}\label{thm:forest}
For each fixed allowed $d$ and every sufficiently large integer $c$,
there is a set $S\subseteq\{1,\ldots,c\}$ for which
\[
 \operatorname{Gal}(L_n(S)/K)=W_{d,n}^{\,|S|}\qquad(n\ge1)
\]
in the natural action. The following exponents are admissible.
\[
\begin{array}{lll}
\toprule
 \text{Input}&\text{Degree}&\text{Size}\\
\midrule
 abc&d\ge3& |S|\gg_d c^{1/7}\\
 abc&d\ge8& |S|\gg_d c^{3/4}\\
 \eqref{eq:forestdef}&d\ge53,\ (d,6)=1& |S|\gg_d c^{5/8}\\
\bottomrule
\end{array}
\]
For either input and any fixed $\delta>0$, one can take
$|S|\gg_{d,\delta}c^{1-\delta}$ for all sufficiently large fixed
degrees in the respective range. In particular the infinite splitting
fields of the selected trees are linearly disjoint over $K$.
\end{theorem}

\subsection{A cost bound for each failed level}
Put $P_m=f^m(0)$, $P_0=0$, and
\[
 A_n(s)=P_n-\beta_s=P_{n-1}^d+s,\quad
 H=\log c,\quad U_n=d^{n-1}H,\quad X=\lfloor c^\lambda\rfloor .
\]
We take $0<\lambda\le1$ fixed and $1\le s\le X$. Induction using
$P_k^d\le P_{k+1}\le 2P_k^d$ for $k\ge1$ gives
$\log P_k=d^{k-1}(H+O_d(1))$. Consequently
$\log A_n(s)=(1+o(1))U_n$ uniformly in $n\ge2$ and $s$ as $c\to\infty$.
Always take $X>d$.

Given $s\in S\subseteq[1,X]\cap\mathbb Z$ and $n\ge2$, call a prime
dividing $A_n(s)$ excluded if it is at most $X$ or divides some
$A_m(t)$ with $m<n$ and $t\in S$. Let $B_n(s)$ be the sum of the logs
of the distinct excluded primes. A prime greater than $X$ cannot
divide two different entries at the same level, by subtraction.

\begin{lemma}[Cost of a missing prime]\label{lem:cost}
Fix a prime $h\mid d$. Let $\mathcal E$ contain the primes
$q\le X$ dividing $A_n(s)$ and every $q$ for which
$h\nmid v_q(A_n(s))$. Write $B=\sum_{q\in\mathcal E}\log q$
for a finite such set. Uniformly in $n\ge2$ and $1\le s\le X$,
rational $abc$ implies
\begin{equation}\label{eq:forestabc}
 \frac{B}{U_n}\ge
 1-\frac{1/d+\lambda/d^{n-1}}{1-1/h}-o(1).
\end{equation}
Under \eqref{eq:forestdef} and $(d,6)=1$ one has
\begin{equation}\label{eq:forestspec}
 \frac{B}{U_n}\ge\gamma-\frac{\lambda}{d^{n-1}}-o(1).
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:cost}]
Write $g=\gcd(P_{n-1}^d,s)$
and divide the defining sum of $A_n(s)$ by $g$. The
radical of the third term has logarithm at most
\[
 h^{-1}\log A_n(s)+(1-h^{-1})B.
\]
The radicals of the first two terms cost at most
$\log P_{n-1}+\log(s/g)$. Inserting these bounds, and using
$\log g+\log(s/g)=\log s$, gives the first bound. Indeed, writing $V=\log A_n(s)$ and rearranging the $abc$
inequality gives
\[
 (1-1/h)(V-B)\le
 \log P_{n-1}+\log s+\frac{\epsilon}{1+\epsilon}V+O_\epsilon(1).
\]
Since $U_n\ge dH$, $\log P_{n-1}/U_n=1/d+O_d(1/H)$ and
$V/U_n=1+O_d(1/H)$, the error in \eqref{eq:forestabc} tends to
zero uniformly by first choosing $\epsilon$ small and then increasing
$c$. Under \eqref{eq:forestdef} with $(d,6)=1$,
every prime outside the support of $s$ in the first term has order
at least five. Primes outside $\mathcal E$ of the third term have order at
least $h\ge5$. An important point here is the
normalization by $g$. A counted prime in $P_{n-1}^d/g$ must divide
$s$ and therefore $g$. It divides $A_n(s)$ and is at most $X$,
so its logarithm is already in $B$. Every counted prime of
$A_n(s)/g$ belongs to $\mathcal E$ as well, since $g\le X$ and any
order outside $\mathcal E$ would be a multiple of $h$. The remaining factor
$s/g$ contributes at most $\log(s/g)$. Thus
\[
 \gamma\log A_n(s)
 \le B+\log(s/g)+\gamma\log g+O(1)
 \le B+\log s+O(1),
\]
which is \eqref{eq:forestspec} after division by $U_n$.
\end{proof}

\subsection{Separating repeated visits and small primes}
Write
\[
 D_n(s)=\sum_{\substack{q\le X\ {\rm prime}\\q\mid A_n(s)}}\log q ,
\quad
 C_{s,t}=\sum_{n\ge2}\frac1{U_n}
  \sum_{m<n}\sum_{\substack{q>X\ {\rm prime}\\q\mid A_n(s),\ q\mid A_m(t)}}\log q
 \qquad(s\ne t),
\]
where levels $m$ start at one. A failure at $(s,n)$ means that
for some prime $h\mid d$ every nonexcluded order is a multiple of $h$.

In the three rows of Theorem~\ref{thm:forest} choose the parameters
in the corresponding rows below. Put $\rho_n=\rho_*$ for $n\ge3$.
\[
\begin{array}{c|cccc|c}
 &\lambda&\theta&\rho_2&\rho_*&
  \lambda\left((d\rho_2)^{-1}+(d(d-1)\rho_*)^{-1}\right)
   \ \text{at most}\\ \hline
1 &2/7&1/2&7/20&117/1000&11680/17199\\
2 &1&3/4&497/1000&57/100&16025/56658\\
3 &1&5/8&43/1000&43/1000&250/559
\end{array}
\]
\begin{lemma}[Simultaneous thresholds]\label{lem:threshold}
In each row, under its indicated hypothesis, failure at $(s,n)$
for any $S\subseteq[1,X]\cap\mathbb Z$ containing $s$ implies
\begin{equation}\label{eq:costfail}
 \frac{D_n(s)}{U_n}+\sum_{t\in S\setminus\{s\}}C_{s,t}
 \ge \rho_n+1/1000
\end{equation}
for sufficiently large $c$. In each row more than $0.004X$ integers
$s\le X$ have a prime factor above $X^\theta$ and satisfy
$D_n(s)<\rho_n U_n$ for every $n\ge2$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:threshold}]
Apply Lemma~\ref{lem:cost} to the excluded primes, with $B=B_n(s)$.
The normalized contribution from primes above $X$ occurring at
earlier levels of the same shift vanishes at $n=2$. For $n\ge3$
it is at most $1/(d-1)+o(1)$ by summing $\log A_m(s)$ for
$2\le m<n$. It is also at most $1/3+o(1)$ for all $d\ge3$.
For $d=3$ and $n=3$ use level two alone. If $d=3$ and $n\ge4$,
levels through $n-2$ cost at most $1/6+o(1)$. Primes shared with
level $n-1$ divide $f(\beta_s)-\beta_s=(c-s)^d+s$, hence cost
at most $d^{2-n}+o(1)$ in total. As $1/6+1/9<1/3$ the claim follows.

After this subtraction all remaining terms are counted on the
left of \eqref{eq:costfail}. In row one
at $d=3$ use $h=3$, and for $d\ge4$ use $h\ge2$.
The cost before subtraction at level two is at least $5/14-o(1)$
in either case. For $n\ge3$ the remaining cost is at least
\[
 \min\left\{1-\frac32\left(\frac13+\frac{2}{63}\right)-\frac13,\,
             1-2\left(\frac14+\frac{2}{112}\right)-\frac13\right\}
 -o(1)=\frac5{42}-o(1).
\]
In row two the respective bounds are $1/2-o(1)$ and
$23/32-1/7-o(1)$. In row three they are
$\gamma-1/53-o(1)$ and $\gamma-1/53^2-1/52-o(1)$.
In each case the displayed lower constant exceeds the respective
threshold by strictly more than $1/1000$.

Start with shifts having a prime factor $p>X^\theta$. There is only
one such prime and it occurs to order one. The number of shifts is
\[
 \sum_{X^\theta<p\le X}\lfloor X/p\rfloor
   =(-\log\theta+o(1))X
\]
by Mertens' theorem and $\pi(X)=o(X)$. On the other hand, every prime
$q\le X$ captures at most $X/q+1$ shifts at level $n$, giving
\[
 \sum_{s=1}^X D_n(s)\le
 \sum_{q\le X}(X/q+1)\log q \le X\log X+O(X),
\]
where the sum on the right is over primes. Discard every shift for
which $D_n(s)/U_n\ge\rho_n$ at any level $n\ge2$.
Summing these bounds over $n$ discards at most $X$ times the last
column of the table, up to $o(X)$. In fact each entry is
smaller than $-\log\theta-4/1000$. This follows by direct
rational comparison with
\[
 -\log\theta>2v+\frac{2v^3}{3},
 \qquad v=\frac{1-\theta}{1+\theta},
\]
using the power series for $\log((1+v)/(1-v))$. This leaves the asserted number of shifts.
\end{proof}

\subsection{Cross collisions and thinning}
\begin{lemma}[Summability across distinct shifts]\label{lem:cross}
With the costs defined above,
\begin{equation}\label{eq:crosscost}
 \sum_{1\le s\ne t\le X} C_{s,t}\ll_d X\log(2X).
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:cross}]
For fixed $m<n$, each prime above $X$ occurs at most once in each
row of values indexed by the shifts. Its contribution summed over all
pairs can therefore be charged to the earlier row, for a total at most
$\sum_t\log A_m(t)\ll X U_m$. After dividing by $U_n$ and summing
over $m<n$, this is $O_d(X)$ per level. To bound the tail,
sum this way only for $m\le n/2$, obtaining $O_d(Xd^{-n/2})$.
If $m>n/2$, the shared prime divides the positive integer
\[
 f^{n-m}(\beta_t)-\beta_s
    =\big(f^{n-m-1}(c-t)\big)^d+s ,
\]
where the power applies to the value of the iterate. As
$0\le c-t\le c=P_1$, its logarithm is $O_d(d^{n-m}H)$.
Summing over all pairs and $m>n/2$ now costs
$O_d(X^2d^{-n/2})$ after normalization.
Using the first estimate through $\lceil2\log_d X\rceil$ and
the tail estimates thereafter proves \eqref{eq:crosscost}.
\end{proof}

\begin{lemma}[Selection of witnesses]\label{lem:select}
With the hypotheses of each row of Theorem~\ref{thm:forest}
there is a set $S$ of size $\gg_d X^\theta$ in which each shift
has a private prime factor above $X^\theta$ of order one.
For $s\in S$, $n\ge2$ and every prime $h\mid d$, some nonexcluded
$q$ satisfies $h\nmid v_q(A_n(s))$. This also holds with $\lambda=1$
and any fixed $1/2\le\theta<1$ when $d$ is sufficiently large
in the range of the chosen input.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:select}]
Start with the shifts retained by Lemma~\ref{lem:threshold}.
Group the remaining shifts by their large prime factor and augment
each group by dummy entries to size $M=\lceil X^{1-\theta}\rceil$,
possible since each prime exceeds $X^\theta$. Select one entry
independently and uniformly per group and ignore dummy entries.
The expected number of genuine shifts is $\gg X^\theta$. The expected
sum of $C_{s,t}$ over distinct selected shifts is
\[
 \ll_d M^{-2}X\log(2X)=o(X^\theta)
\]
by \eqref{eq:crosscost}. Discard selected shifts $s$ with total
outgoing cost at least $1/1000$. At most $1000$ times the total
selected cost are lost, so there is a choice retaining
$\gg X^\theta$ shifts. Deletion only decreases the costs.
For the resulting $S$, \eqref{eq:costfail} fails everywhere.
Hence each $s\in S$, $n\ge2$ and prime $h\mid d$ admit a prime
$q>X$ dividing $A_n(s)$ with $h\nmid v_q(A_n(s))$ and dividing no
earlier or other current entry of the selected set.

The same proof for any fixed $1/2\le\theta<1$ uses $\lambda=1$
and the thresholds of row two or three when $d$ is sufficiently
large. The final column then tends to zero, giving the asserted
near-linear exponent.
\end{proof}

\subsection{From prime orders to the full product}
\begin{lemma}[Kummer criterion for a family]\label{lem:witness}
For $d\ge2$ let $S$ be a finite family of nonzero rational shifts
with regular disjoint trees. Suppose the classes of $-s$ are
independent in $K^\times/K^{\times d}$. At each level $2\le n\le N$,
for each $s\in S$ and prime $h\mid d$, suppose a rational prime $q$
exists with $q\nmid d$ and all shifts integral at $q$, such that
\[
 h\nmid v_q(A_n(s)),\qquad
 v_q(A_m(t))=0\quad
 (1\le m\le n,\ t\in S,\ (m,t)\ne(n,s)).
\]
Then the joint group is the full product through depth $N$.
The statement holds also for $N=\infty$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:witness}]
At level one the polynomials are $X^d+s$. Kummer theory gives
the product $C_d^{|S|}$ by the independence hypothesis.
Suppose the result holds through $n-1$. The new radicands in
$L_{n-1}(S)$ are $\xi-c$ for the roots $\xi$ of
$f^{n-1}(X)-\beta_s$ for all selected $s$. For each fixed $s$ their
product is $\pm A_n(s)$. Fix $h\mid d$ prime and the witness $q$
above. The preceding polynomials have separable reductions modulo
$q$. Indeed the derivative of $f^{n-1}$ is
$d^{n-1}\prod_{j=0}^{n-2} f^j(X)^{d-1}$, so a repeated root would
require an earlier critical entry to vanish modulo $q$. Thus the
previous splitting field is unramified there. At any prime above
$q$, exactly one radicand for this $s$ has positive valuation, namely
$v_q(A_n(s))$, because the roots have distinct reductions. All
radicands for other shifts are units. By transitivity at the
preceding level one can transport this valuation to any specified
coordinate of this tree. In a multiplicative relation modulo $d$th
powers the exponent of that coordinate must therefore be divisible
by $h^{v_h(d)}$. Repeating for each $h$ gives independence modulo
$d$ at every coordinate. Kummer theory gives the entire relative
group $C_d^{\,|S|d^{n-1}}$. Over $K$ the action respects multiplication
by $\mu_d$ in each fibre, so the ambient group is the indicated
product of iterated wreath products. Equality of orders proves the
claim. Passing to inverse limits proves linear disjointness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:forest}]
Take the set $S$ of Lemma~\ref{lem:select}. At each private prime
$p>X^\theta>d$, unramified in $K$, only its own shift has nonzero
order, equal to one. Thus a relation of the first-level classes forces
every exponent to vanish modulo $d$. The nonexcluded primes supplied
by the lemma satisfy the remaining conditions of
Lemma~\ref{lem:witness}. This gives the product at all levels.
Since $X^\theta\asymp c^{\lambda\theta}$, the three rows give
exponents $1/7,3/4,5/8$. For the last assertion take
$\theta=\max(1/2,1-\delta)$ and $\lambda=1$.
\end{proof}

\subsection{Optimal order for rational shifts of bounded height}
\label{sec:rat}

The integer constraint in Theorem~\ref{thm:forest} is important.
Allowing denominators makes it possible to attain the upper
order of magnitude at a fixed degree. We use height
$\operatorname{ht}(s/t)=\max(s,t)$ for a reduced positive fraction.
The definition of $L_n$ is unchanged, with $\beta_x=c-x$ for a
rational shift $x$.

\begin{theorem}\label{thm:rat}
Fix $d\ge3$. Let $p$ be its smallest prime divisor and put
$w=p/(p-1)$. Under rational $abc$ set
\[
 \alpha=\begin{cases}
 3/10,& d=3,4,\\
 (d-w)(d-1)/(2wd),&d\ge5 .
 \end{cases}
\]
Alternatively under \eqref{eq:forestdef} one may take
$\alpha=\gamma d/4$ for $d\ge29$ coprime to six.
For every sufficiently large $c$ and every sufficiently large
$X\le c^\alpha$, there exists $S\subset(0,1)\cap\mathbb Q$ with
\[
 \operatorname{ht}(x)\le X\quad(x\in S),\qquad
 |S|\gg_d X/\log X,\qquad
 \operatorname{Gal}(L_n(S)/K)=W_{d,n}^{|S|}\quad(n\ge1).
\]
This order is optimal under the height constraint even at depth
one. In particular $X=c$ is permitted under $abc$ for $d=5$
and for every $d\ge7$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:rat}]
Take integer $X$ by rounding down. Let $\mathcal T$ be the primes
in $(X/2,X]$, $T=|\mathcal T|\sim X/(2\log X)$, and
$M=\lfloor X/2\rfloor$. Use all candidates $x=s/t$ with
$1\le s\le M$ and $t\in\mathcal T$. Retaining at most one per
denominator gives first-level independence, since the valuation
at its denominator is $-1$ and all other retained shifts are units
there. All targets lie in $(c-1,c)$ and are regular and disjoint
as before.

Write $H=\log c$, $a=(\log X)/H\le\alpha$, and for $n\ge2$ set
\[
 B_n(x)=tP_{n-1}^d+s,\qquad
 D_n(x)=\sum_{\substack{q\le X\\q\ {\rm prime},\ q\mid B_n(x)}}\log q .
\]
Uniformly $\log B_n(x)/H=d^{n-1}+a+O_d(d^{n-1}/H)$.
Given a retained set, exclude the primes up to $X$, those in its
earlier entries and those in other entries at the current level.
Let $E_n(x)$ denote the log sum of the distinct excluded primes
in $B_n(x)$. Call this level a failure if for some prime
$\ell\mid d$ every nonexcluded valuation is divisible by $\ell$.

\smallskip
\noindent\emph{Cost of failure.}
Normalize $tP_{n-1}^d+s=B_n(x)$ by
$g=\gcd(tP_{n-1}^d,s)$. For $abc$, the logarithmic radical costs
of the first two terms are at most
$\log t+\log P_{n-1}+\log(s/g)$. The third costs at most
$\ell^{-1}\log B_n+(1-\ell^{-1})E_n$.
Moving $\log g$ to the right as in \eqref{eq:forestabc} gives
\[
 E_n/H\ \ge\ d^{n-1}-w d^{n-2}-(2w-1)a-o(d^{n-1}).
\]
For the alternative hypothesis every prime counted in
$tP_{n-1}^d/g$ either divides $t$ or divides $g$ and hence $B_n$.
The latter primes are already charged in $E_n$. The primes of
$B_n/g$ with valuation at most three must be excluded, since
$\ell\ge5$. Thus
$\gamma\log B_n\le E_n+\log t+\log(s/g)+\gamma\log g+O(1)$,
and hence
\[
 E_n/H\ \ge\ \gamma d^{n-1}-(2-\gamma)a-o(d^{n-1}).
\]
Errors here and below are uniform after division by $d^{n-1}$
as $c,X\to\infty$.

We subtract the cost of primes $q>X$ shared with the same shift
at indices $2\le m<n$. In units of $H$ this costs at most
$\sum_{m=2}^{n-1}(d^{m-1}+a)+o(d^{n-1})$.
For $d=3,4$ and $n\ge4$ replace the last summand by
$d(1+a)+o(1)$. Indeed primes common to the last two levels divide
$(ct-s)^d+st^{d-1}$ by the orbit relation. The remaining
necessary cost at failure, from $D_n$ and the other shifts, is
at least $(R_n+\eta d^{n-1})H$ for some fixed $\eta>0$ and the
following thresholds.
\[
\begin{array}{lccc}
\toprule
 &R_2&R_3&R_n\ (n\ge4)\\
\midrule
 abc,\ d=3,4&89/100&59/100&d^{n-1}/7\\
 abc,\ d\ge5&\alpha(1+2/(d-1))&d^2/3& d^{n-1}/3\\
 \eqref{eq:forestdef},\ d\ge29,\ (d,6)=1&
 3\alpha/2&\gamma d^2/3&\gamma d^{n-1}/3\\
\bottomrule
\end{array}
\]
Here are details of the margins. For $d=3,4$ the leading costs
at levels two and three are at least $9/10$ and $3/5$. At $n\ge4$
the remaining coefficient of $d^{n-1}$ is at least
\[
 1-\frac wd-\frac1{d(d-1)}
 -\frac{(2w+n-4)\alpha+d(1+\alpha)}{d^{n-1}} .
\]
The last fraction decreases with $n$ and substitution at $n=4$
gives a strict margin over $1/7$ in both degrees.
For $d\ge5$ the leading level-two cost is
$\alpha(1+2w/(d-1))$. For $n\ge3$ the coefficient is at least
\[
 1-\frac wd-\frac1{d-1}-\frac{(2w+n-3)\alpha}{d^{n-1}}
 \ \ge\ 1-\frac wd-\frac1{d-1}-\frac{2w\alpha}{d^2}.
\]
This exceeds $1/3$ by direct substitution for $d=5,6$ and by
$w\le2$, $2w\alpha<d$ thereafter. For the alternative hypothesis
the level-two cost exceeds $2\alpha$, and for $n\ge3$ the
coefficient is at least $\gamma-1/(d-1)-3\gamma/(4d)$,
strictly above $\gamma/3$ for $d\ge29$
with $\gamma=7187/112500$.

\smallskip
\noindent\emph{Small primes.}
For a fixed denominator $t$, every $q\le X$ captures at most
$M/q+1$ numerators. Hence
$\sum_{s=1}^M D_n(s/t)\le M\log X+O(X)$ at every level.
Discard candidates for which $D_n(x)\ge R_n H$ at any $n$.
The discarded proportion for each denominator is at most
$\alpha\sum_{n\ge2}1/R_n+o(1)$. The three upper limits are
respectively bounded by
\[
 \frac3{10}\left(\frac{100}{89}+\frac{100}{59}+\frac7{18}\right),
 \quad
 \frac{d-1}{d+1}+\frac{3(d-w)}{2w d^2},
 \quad
 \frac23+\frac3{4(d-1)} .
\]
All are strictly below one. In particular at least $\kappa_d M$
candidates survive per denominator for some $\kappa_d>0$.

\smallskip
\noindent\emph{Collisions including equal levels.}
For candidates $x=s/t$, $y=v/u$ with $t\ne u$, put
\[
 C(x,y)=\sum_{n\ge2}\frac1{d^{n-1}H}
 \sum_{m=2}^n\ \sum_{\substack{q>X\ {\rm prime}\\
   q\mid B_n(x),\ q\mid B_m(y)}}\log q .
\]
We claim
\begin{equation}\label{eq:ratcost}
 \sum_{t\ne u}\ \sum_{s,v\le M} C(s/t,v/u)
       \ll_d T^2 M\log X .
\end{equation}
For fixed $m\le n$ and fixed $y$, each prime over $X$ dividing
$B_m(y)$ occurs for at most one numerator for each denominator
$t$. Charging to $B_m(y)$ costs $O_d(T^2M d^{m-n})$ after
normalization and summation. This proves the desired bound through
$n\le J=\lceil 4\log_d X\rceil$ and handles the whole tail with
$m\le n/2$ by a geometric series.
For $m>n/2$ each shared prime divides the numerator of
$f^{n-m}(c-y)-(c-x)$. This difference is nonzero even for $m=n$
because $x\ne y$. Its numerator has logarithm
$O_d(d^{n-m}H)$. Indeed for the logarithmic height $h_0$ on
rationals one has $h_0(f(z))\le d h_0(z)+H+\log 2$ by clearing
denominators, and $h_0(c-x),h_0(c-y)=O_d(H)$. Summing the
resulting geometric series over $m>n/2$ and $n>J$ costs
$O_d(T^2 M^2 d^{-J/2})$. This proves \eqref{eq:ratcost}.

Independently for each denominator, choose a uniform numerator
from $[1,M]$ with probability $\delta$, choosing none otherwise.
Delete discarded candidates. The expected number retained is
at least $\kappa_d\delta T$. By \eqref{eq:ratcost} the expected
sum of their ordered costs is
$O_d(\delta^2 T^2\log X/M)=O_d(\delta^2 T)$.
Delete each shift whose outgoing cost is at least $\eta$.
The expected loss is $O_d(\delta^2 T/\eta)$, so a sufficiently
small fixed $\delta$ leaves $\gg_d T$ shifts for some choice.
Failure is then impossible by the two cost bounds. Every
witness exceeds $X$, hence misses all denominators. The
Kummer induction above proves the full product.

Finally any rational shift of height at most $X$ has its
first-level class generated by $-1$ and the primes up to $X$.
The number of independent classes is at most $\pi(X)+1$ by
cardinality, proving optimality in order.
\end{proof}

\section{Joint orbit visits and periodicity}\label{sec:primes}
We count visits at strictly positive times. This convention matters
when $\beta_s=0$. Periodicity means $f^j(\beta_s)=\beta_s$
in the residue field for some $j\ge1$. A relative density in a
reduced residue class uses the number of primes in that class as
denominator.
\begin{corollary}\label{cor:forestprimes}
Take any $r\ge1$ selected shifts and call that subset $T$. For a
reduced class $a\bmod d$ put $b=\gcd(a-1,d)$. At fixed depth $n$,
the relative density among primes $q\equiv a\bmod d$ such that
each of the $r$ polynomials $f^n(X)-\beta_s$ has a root modulo $q$
is $u_n(b)^r$, where
\[
 u_0(b)=1,\qquad u_{n+1}(b)=\frac{1-(1-u_n(b))^b}{b},
 \qquad u_n(b)\sim\frac{2}{(b-1)n}\quad(b>1).
\]
Consequently the density of primes at which all $r$ targets reduce
to periodic points of $f$ equals
\[
 \prod_{p\mid d}\frac{p-2}{p-1}
\]
with the product over primes. Among primes with $\gcd(q-1,d)>1$
each of the following conditions defines a set of density zero.
\begin{enumerate}
\item all $r$ targets are periodic modulo $q$,
\item for each $s\in T$ some $A_m(s)$ with $m\ge1$ vanishes modulo $q$.
\end{enumerate}
Assume additionally GRH for the Dedekind zeta functions of $L_n(T)$
for all $n$. The number of such primes up to $x$ satisfying either
condition is
\[
 \ll_{d,c,T}\frac{x}{\log x\,(\log\log x)^r}.
\]
The hitting times may differ from shift to shift. For even $d$ this
last bound counts all primes apart from a possible exception at two.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:forestprimes}]
The field $L_n(T)$ is Galois over $\mathbb Q$. The condition of
fixing a leaf in every tree is conjugacy invariant in the full
group because all targets are rational. Label each fibre using
multiplication by a fixed primitive $d$th root of unity. In the
coset acting on this root by $a$, every map between fibres has
the form $j\mapsto aj+t$ on $\mathbb Z/d\mathbb Z$. Every tuple
of translations $t$ at all internal vertices of all trees occurs
exactly once. Indeed the action is faithful, and the coset has
size $|W_{d,n}|^r$, the number of such tuples. Therefore the
translations are independent and uniform. A fibre over a fixed
vertex has $b$ fixed points with probability $1/b$, and zero
otherwise. Conditioned on the presence
of $b$ fixed children, the subtrees above them have independent
translations. Their simultaneous failure to supply a fixed leaf
has probability $(1-u_n(b))^b$. This proves the recurrence.
For good primes the Frobenius permutation has a fixed leaf exactly
when the polynomial has a root in the prime field. Chebotarev
therefore gives the claimed relative density. For $b>1$ the recurrence decreases to zero and
$1/u_{n+1}(b)-1/u_n(b)\to(b-1)/2$.

Periodic points have preimages at every depth. For $b=1$ the
map permutes $\mathbb F_q$, so every target is periodic. Counting
these classes by the Chinese remainder theorem gives the product.
For the second condition a hit at time $m\ge n$ yields a root
$P_{m-n}$ at depth $n$. The finitely many primes of earlier hits
do not affect the density.

For the quantitative assertion let $N=[L_n(T):\mathbb Q]
=\varphi(d)d^{r(d^n-1)/(d-1)}$. By the derivative calculation, all
ramified primes divide $d\prod_{s\in T}\prod_{m=1}^n A_m(s)$,
of logarithm $O_{d,c,T}(d^n)$. The standard local different bound
$v_{\mathfrak q}(\mathfrak D)\le e-1+e v_q(e)$ for ramification
index $e$ therefore gives
$\log|\Delta_{L_n(T)}|/N\ll_{d,c,T}d^n+\log N$.
Use the effective Chebotarev theorem under Dedekind GRH in
Cojocaru, Fouvry and Murty~\cite[Theorem~2.3]{CFM}.
Its error for a conjugacy-stable subset has a factor bounded by
the size of that subset, here at most $N$. The main term for each class with $b>1$ is
$u_n(b)^r\operatorname{Li}(x)/\varphi(d)$ and the error is
$O_{d,c,T}(N\sqrt x(\log x+d^n+\log N))$.
Choose $n=\lfloor(\log\log x)/(2\log d)\rfloor$. Then
$N=x^{o(1)}$ and the number of primes lost to early hits or
ramification is $O_{d,c,T}(d^n)$. This proves the bound.
\end{proof}

\begin{corollary}\label{cor:binomial}
Assume only the full product at a finite depth $n$ for $r$
targets. Among primes $q\equiv a\bmod d$, the relative density
of primes at which exactly $k$ targets have preimages of depth
$n$ equals
\[
 \binom{r}{k}u_n(b)^k(1-u_n(b))^{r-k}.
\]
Here $0^0=1$ in the degenerate case. The sum of these probabilities for $k\ge k_0$ bounds the relative
upper density of primes for which at least $k_0$ targets are
each either periodic or visited by the critical orbit at positive time.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:binomial}]
The independent translation labels in the previous proof imply
independent fixed-leaf events conditional on the cyclotomic class.
Outside the finite set of early hits, both properties individually
imply the fixed-leaf event. This implication also permits different
properties at different targets.
\end{proof}

\section{Effective selection and an explicit family}\label{sec:alg}
\subsection{Deterministic selection without large factorizations}
\begin{corollary}\label{cor:deterministicforest}
In any one of the three explicit rows of Theorem~\ref{thm:forest}
there is a deterministic algorithm which, for sufficiently large $c$
and $1\le r\le c^{\lambda\theta}/1000$, returns $r$ targets with the
full simultaneous Galois group at all levels. For fixed $d$ the bit
complexity is polynomial in $r+\log c$. The validity threshold in $c$
is conditional on the corresponding height inequality.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:deterministicforest}]
The proof works unchanged as $X\to\infty$ with $X\le c^\lambda$,
since it only used $\log X\le\lambda H$. Use
\[
 X=\max\{\lceil(500r)^{1/\theta}\rceil,\lceil\log_2 c\rceil\}.
\]
This is at most $c^\lambda$ for all sufficiently large $c$ in the
stated range. Set $J$ equal to the least integer with $d^J\ge X^8$.
Truncate the tests at level $J$. For $n>J$ one has
$D_n(s)/U_n\le X\log X/U_n=o(1)$ uniformly. The tail bound in
\eqref{eq:crosscost} gives $O_d(X^2d^{-J/2})=o(1)$ even for the sum
of the omitted cross costs over all ordered pairs.

Up to level $J$ replace each cross-prime sum in $C_{s,t}$ by the
logarithm of the gcd of the two entries with all prime factors at
most $X$ removed. This majorizes the old cost. The proof of
\eqref{eq:crosscost} still applies. For fixed $m<n$ each prime above
$X$ occurs at most once per row, and the entire gcd divides
$f^{n-m}(\beta_t)-\beta_s$ by reduction modulo that gcd.
Both gcds and $D_n(s)$ can be computed using trial division only
through $X$. For rational upper bounds, use binary logarithms in
all ratios, round the numerator logarithm of each integer product
up to the next integer, and round $\log_2 c$ down. On nontrivial
cross products this changes the cost by a factor $1+o(1)$ uniformly,
because the product exceeds $X$. Assign cost zero to the empty product.
For $D_n(s)$ the rounded denominator changes the cost by a factor
$1+O(1/H)$. Rounding the numerator adds at most
$O(1/U_n)$, summing to $O_d(1/H)$ per shift. Applying the same
aggregate bound for discarded shifts therefore changes its upper
bound by $o(X)$.

By the rational margins in Section~\ref{sec:forest}, the three
numerical rows leave at least $0.004X$ shifts before grouping for
all sufficiently large $c$.
For a selection use the score equal to the number of genuine shifts selected minus
$2000$ times the sum of the computed ordered cross costs.
Its mean is at least $(0.004-o(1))X^\theta$. Pick an entry in each
group successively to maximize the conditional expected score.
It is a sum of single and pair terms, so all conditional means are
computed directly using weights $1$, $1/M$, $1/M^2$ or zero. The
final score is at least the original expectation. Discard shifts
with computed outgoing cost at least $1/2000$. The retained count
is at least the score, hence exceeds $r$ because $X^\theta\ge500r$. The neglected tail is
less than $1/2000$ for large $c$, so \eqref{eq:costfail} remains
impossible after restricting to any $r$ survivors.

All critical entries used have $O_d(X^8\log c)$ bits. The numbers
of shifts, pairs, levels and trial divisors are polynomially bounded
in $X$, and the rational score computations have polynomial bit
length. Since $X$ is polynomial in $r+\log c$, the complexity claim
follows. All root ceilings defining $X$, the prime threshold and
$M$ can be computed by comparing integer powers, since the
parameters are fixed rationals. The algorithm needs no explicit
$abc$ constant as input. This does not give an effective uniform
threshold for the validity of its output under qualitative $abc$.
\end{proof}

\subsection{An explicit simultaneous example}
\begin{corollary}\label{cor:explicitforest}
Assume the height estimate of~\cite[Theorem~1.3]{I} with the stated
constant $77\log 2$ in place of $O(1)$ in \eqref{eq:forestdef}.
For $f(X)=X^{1009}+257$ the $55$ targets
\[
 \{\;257-p:p\le257,\ p\text{ prime}\;\}
\]
have the full simultaneous group at all levels over
$\mathbb Q(\mu_{1009})$. In particular the target zero is included.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:explicitforest}]
More generally take $d\ge5$ coprime to six, $c\ge2$,
$S=\{p\le c:p\text{ prime},\ p\nmid d\}$, $r=|S|$, and
$H=\log c$. A sufficient criterion is
\[
 \frac{r}{d-1}\left(1+\frac{\log2}{(d-1)H}\right)
 +\frac{1}{d}\left(1+\frac{\log d}{H}
                  +\frac{77\gamma\log2}{H}\right)<\gamma .
\]
Indeed the first level entries are the primes in $S$. At all later
levels exclude primes dividing $d$ and the earlier entries. This
already excludes every prime at most $c$, hence every possible
same-level collision. The cost of excluded primes at level $n$ is at
most
\[
 \log d+r\sum_{m<n}d^{m-1}\left(H+\frac{\log2}{d-1}\right),
\]
since $A_m(s)\le P_m$ and $P_{m+1}\le2P_m^d$. A failed level would
force $\gamma d^{n-1}H$ to be at most this cost plus $H+77\gamma\log2$
by the proof of \eqref{eq:forestspec}. Division by $d^{n-1}H$ for
$n\ge2$ contradicts the criterion. The Kummer argument applies
unchanged. For $d=1009,c=257$ trial division gives $r=55$.
Using $H>8\log2$ and $\log d<10\log2$ bounds the left side by
$0.058<\gamma$.
\end{proof}

\section{Unconditional products at finite depth}\label{sec:finite}
The requirement of infinitely many levels matters. We give a uniform
existence theorem with growing depth and an exact computation for
the family in Corollary~\ref{cor:explicitforest}. Neither uses
a height conjecture.

\subsection{Simultaneous growth in depth and number of trees}
\begin{theorem}\label{thm:crtforest}
Fix $d\ge3$ and $0<\epsilon<1$. For every sufficiently large $c$
and each positive integer
\[
 h\le(1-\epsilon)\sqrt{\log c/\log d}
\]
there is a set $S\subseteq[1,c]\cap\mathbb Z$ with
\[
 |S|\gg_{d,\epsilon}\frac{c^{1/h}}{h d^h\log c},
 \qquad \operatorname{Gal}(L_h(S)/K)=W_{d,h}^{|S|}.
\]
In particular at each fixed depth the size is
$\gg_{d,h}c^{1/h}/\log c$. Near the upper end of the displayed
range the size still grows at least as $\exp(\delta\sqrt{\log c})$
for some $\delta>0$ depending on $d,\epsilon$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:crtforest}]
Put $Y=c^{1/h}/4$ and use primes $q\in(Y,2Y]$ at which
$P_1,\ldots,P_h$ are distinct modulo $q$. The excluded primes
have total log weight at most
\[
 \sum_{i<j\le h}\log(P_j-P_i)\ll_d h d^h\log c=o(Y).
\]
In fact $\log(c^{1/h}/d^h)\ge
((1-\epsilon)^{-1}-(1-\epsilon))\sqrt{\log c\log d}$.
By the prime number theorem we can partition the available primes,
apart from fewer than $h$ leftovers, into
$\gg Y/(h\log Y)$ disjoint groups of size $h$, with all primes
greater than $d$.

In each group assign a distinct $q_j$ to each $1\le j\le h$ and
impose $s\equiv c-P_j\bmod q_j$. The product $Q$ of the $q_j$
is at most $c/2^h$. Starting with the least positive simultaneous
solution, take the first $h+1$ representatives spaced by $Q$.
They all lie in $[1,c]$, since $h+1\le2^h$. For each $j$ at most
one representative has $q_j^2\mid A_j(s)$, as $q_j>h$ and
$q_j^2\nmid Q$. Choose a remaining representative. Then $q_j$
occurs simply in $A_j(s)$ and divides no other entry of this
representative through depth $h$.

Make a graph on the groups. Draw a directed edge to another group
when one of its assigned primes divides some entry of the source
representative. The outgoing degree is at most
\[
 \frac{\sum_{j\le h}\log A_j(s)}{\log Y}
 \ll_d \frac{d^h\log c}{\log Y}.
\]
This also bounds half the average degree of the underlying undirected
graph, in every induced subgraph. Repeatedly choose a vertex of at
most that average degree and delete it and its neighbors, retaining
the chosen vertex. The resulting independent set has size at least
a constant times $Y/(h d^h\log c)$.
Its representatives are distinct since equal representatives would
cause an edge. The witnesses now work simultaneously for all entries.
They need not exceed the shifts, since the graph excluded same-level
collisions directly. The Kummer induction in
Lemma~\ref{lem:witness} therefore applies at every level through $h$.
\end{proof}

\subsection{Prescribed shifts at every sufficiently large coefficient}

The congruence argument chooses the shifts after seeing $c$. We
can reverse the order of choice. The price is a much larger
threshold for $c$. We write $v_p$ for the normalized valuation
on $\mathbb Q$ and use the same symbol for an extension to
$\overline{\mathbb Q}_p$.

\begin{theorem}\label{thm:prescribed}
Let $d\ge3$. Let $S$ be a nonempty set of $r$ nonzero rational
numbers $s=a_s/b_s$ in lowest terms, with $|a_s|,b_s\le X$,
$b_s>0$ and $X\ge2$. Suppose that for each $s$
there is a prime $p_s\nmid d$ with
\[
 v_{p_s}(s)>0,\qquad \gcd(v_{p_s}(s),d)=1,\qquad
 v_{p_s}(t)=0\quad(t\in S,\ t\ne s).
\]
For every fixed depth $h$ all sufficiently large integers $c$
give the full product $W_{d,h}^r$ over $K$ for the prescribed
targets $c-s$. In fact, with $D=d^{h-1}$, $\nu=3$ for odd $d$
and $\nu=4$ otherwise, it suffices that $c\ge 2X$ and
\begin{equation}\label{eq:effect}
 \log\log c > C_d\,r h D^{\nu+1}(D+\log X)
\end{equation}
with $C_d=1000d^3$. No height conjecture
enters this assertion.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:prescribed}]
The targets lie in $[c/2,3c/2]$ and none equals $c$.
For $c\ge 2X\ge4$ we have $f(c/2)>3c/2$, so no forward
relation is possible and all targets avoid the critical orbit.
The prime $p_s$ proves independence at level one by valuation,
as in Theorem~\ref{thm:forest}. Take $h\ge2$. Let $P_0(T)=0$,
$P_{i+1}(T)=P_i(T)^d+T$, and put
\[
 B_{j,s}(T)=b_sP_{j-1}(T)^d+a_s,\qquad 2\le j\le h .
\]
We claim that each $B_{j,s}$ has at least $d$ simple roots
belonging to no other $B_{i,t}$ in this family.

Fix $(j,s)$ and work over $\overline{\mathbb Q}_{p_s}$.
For each of the $d$ roots $z$ of $z^d=-s$, Hensel's lemma applied
over $\mathbb Q_{p_s}(z)$ to $P_{j-1}(T)-z$ at $0$ gives a root
$\tau$ of positive valuation, since $P_{j-1}'(0)=1$.
Thus the resulting $d$ roots are distinct and simple. Write
$u_i=P_i(\tau)$ and $v=v_{p_s}(\tau)>0$. For $i\ge1$,
$u_i/\tau$ reduces to one, so $v_{p_s}(u_i)=v$.
Furthermore $u_{i+1}-u_i=u_i^d-u_{i-1}^d$ and for $i\ge2$
the factor left after division by $u_i-u_{i-1}$ has valuation
$(d-1)v$, since its quotient by $\tau^{d-1}$ reduces to $d$.
Starting with $u_2-u_1=\tau^d$ gives nonzero successive
differences of strictly increasing valuation. Telescoping shows
all $u_i$ for $i\ge1$ are different, and so are their $d$th
powers because $u_i^d=u_{i+1}-\tau$. No other $B_{i,s}$ vanishes
there. For $t\ne s$, the unit $t$ cannot equal $-u_{i-1}^d$.
This proves the claim.

Factor $B_{j,s}$ over the rationals and let $F$ be the product,
in primitive integral form, of the irreducible factors occurring
once in it and in none of the other polynomials. The claim gives
$3\le d\le N=\deg F\le D$ and $F$ is squarefree. Let $M$ be the
absolute value of the product of $d\prod_{t\in S}a_tb_t$ and
the resultants of $F$ with $B_{j,s}/F$ and all the other
$B_{i,t}$. This is a nonzero integer. A prime $q\nmid M$
dividing $F(c)$ therefore occurs in the critical entry
$P_{j-1}(c)^d+s$ with exactly the valuation of $F(c)$, and in no
other entry up to depth $h$.

Fix a prime $\ell\mid d$. If no such $q$ has valuation prime to
$\ell$, extract all $\ell$th powers to obtain
\[
 F(c)=b y^\ell,\qquad y\in\mathbb Z,\qquad
 1\le |b|\le M^{\ell-1}.
\]
The sign can be absorbed in $b$, and $F(c)\ne0$ by positivity
of $B_{j,s}(c)$ since $c^d>X$. Apply B\'erczes, Evertse and Gy\H ory
\cite[Theorems~2.1 and 2.2]{BEG} over $\mathbb Q$ with only
the infinite place. Their bounds for a polynomial without
multiple roots, of degree at least three in the square case
and at least two otherwise, imply
\[
 \log\log c\ll_d N^\nu
 \bigl(\log(2N)+\log\|F\|_1+\log(2M)\bigr),
\]
where $\|F\|_1$ is the sum of absolute coefficients. Indeed the
bounds on $\log c$ have respective factors $(6N)^{14\ell^3N^3}$
and $(4N)^{212N^4}$ and an exponential with exponent at most
$\max(8\ell^2,50)N^\nu\log\max(\|F\|_1,|b|)$.

To verify the constant, put $U=D+\log X$. We have
$\|P_i\|_1=P_i(1)\le 2^{(d^{i-1}-1)/(d-1)}$
for $i\ge1$ by induction. Hence $\|B_{i,t}\|_1\le X2^D$.
Each integral factor $G$ satisfies $\log\|G\|_1\le2U$.
Indeed $\|G\|_1$ is at most $2^{\deg G}$ times its Mahler
measure by expanding in its roots. That measure is multiplicative,
at least one for nonzero integral polynomials and at most
the sum of absolute coefficients by the mean-value formula
on the unit circle. Each Sylvester determinant has at most
$2D$ rows of Euclidean norm at most $\exp(2U)$, so Hadamard's
bound gives
\[
 \log M\le \log d+2r\log X+4rhDU\le 7rhDU.
\]
Thus $\log\max(\|F\|_1,|b|)\le7drhDU$. Taking logs in the
quoted bounds and using $\log(6N)\le2D$ gives
\[
 \log\log c\le D^\nu
 \left(2D\max(14d^3,212)+7drhDU\max(8d^2,50)\right)
 <1000d^3 rhD^{\nu+1}U .
\]
This contradicts \eqref{eq:effect}. This supplies all required witnesses. They avoid the denominators,
so the Kummer argument of
Lemma~\ref{lem:witness} applies over the corresponding valuation
rings without change.
\end{proof}

For example, let $L=\log\log c$, take all primes up to $L^{1/3}$
not dividing $d$, and take $h=\lfloor\log_d(L)/12\rfloor$.
Then the right side of \eqref{eq:effect} is
$O_d(L^{5/6}\log L)=o(L)$. This is an unconditional family
with increasing depth and a prescribed growing initial segment
of prime shifts. In particular, the list of the first
$55$ primes works for $d=1009$ through depth $64$ and indeed
through any other fixed depth once $c$ is sufficiently large.
The threshold depends on that depth. The sufficient bound does not cover $c=257$.
The largest prescribed shift is $257$, so even $c\ge2X$ fails.
The determinant certificate below treats this coefficient separately.

\subsection{Independence across different degrees and depths}
The next criterion separates two questions. One is whether each
tree has the full group, the other whether the trees are
independent. We use the level characters of the cyclic wreath
groups as in Ferraguti and Pagano~\cite[\S2]{FP}. The criterion
allows the polynomial as well as the depth to vary among trees.

\begin{lemma}\label{lem:frattini}
Let $F$ be a characteristic-zero field containing $\mu_{d_i}$
for $1\le i\le r$. For each $i$ let $f_i(X)=X^{d_i}+c_i$
with $d_i\ge2$ and $c_i\in F$, take $\beta_i\in F$ and fix
a positive depth $h_i$ with $f_i^j(0)\ne\beta_i$ for
$1\le j\le h_i$. Let
\[
 D_{i,j}=(-1)^{d_i^{j-1}}(f_i^j(0)-\beta_i).
\]
The simultaneous image is $\prod_i W_{d_i,h_i}$ if and only if
both of the following hold.
\begin{enumerate}
\item Each individual image is $W_{d_i,h_i}$ over $F$.
\item For each prime $\ell$ dividing some $d_i$, the classes
of all $D_{i,j}$ with $\ell\mid d_i$, $1\le j\le h_i$,
are independent in $F^\times/F^{\times\ell}$.
\end{enumerate}
The individual condition is redundant for every tree whose
degree is a power of a prime. In particular, in common odd
prime degree $\ell$ the test reduces to one matrix of classes
$A_j(s)$ modulo $\ell$th powers in the setting of this paper.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:frattini}]
Choose a primitive root of unity of order $d_i$ for each tree.
Label each fibre by its powers starting with one chosen child.
An element of the ambient group acts by a tuple of translations
between fibres. Their sum at level $j$ is a homomorphism into
$\mathbb Z/d_i\mathbb Z$, since composition permutes the
summands. Each level has an element translating a single fibre
by one and preserving all labels at every other level.
Thus the sums are jointly onto. These elements, one per level,
generate each wreath group by induction, since the preceding
group is transitive on the parents. Each generator has order
$d_i$, so the level sums give its entire abelianization.

Multiply the chosen children over all parents at depth $j-1$.
The resulting element $z$ satisfies
\[
 z^{d_i}=\prod_\xi(\xi-c_i)
 =(-1)^{d_i^{j-1}}\big(f_i^{j-1}(c_i)-\beta_i\big)=D_{i,j}.
\]
The level sum modulo $\ell\mid d_i$ describes the character
of $z^{d_i/\ell}$ relative to the induced primitive $\ell$th
root. Different choices of generator only rescale the characters
by units. By Kummer theory the second condition is exactly
surjectivity onto each maximal elementary abelian quotient.
It is therefore necessary. For a tree of prime-power degree,
the whole wreath group is a finite $\ell$-group. A proper
subgroup lies in a maximal subgroup, normal of index $\ell$,
so it cannot surject on this quotient. This proves the
redundancy assertion.

Now assume both conditions. If the image is proper, add trees
in sequence and stop at the first proper projection. This is
a subdirect product of the preceding full product and the new
group. By Goursat's lemma there is a common nontrivial quotient
on which their projections agree up to isomorphism. Each
wreath group is solvable by its recursive abelian kernels.
Consequently the common quotient maps onto a cyclic group
of some prime order $\ell$. Equality in that quotient gives
a nontrivial linear relation among the level sums modulo $\ell$,
since all maps to this cyclic group factor through the
abelianizations just computed. This contradicts the second
condition. For odd prime degree the sign is itself an $\ell$th
power, giving the last statement.
\end{proof}

\subsection{The degree 1009 certificate}

\begin{theorem}\label{thm:64}
For $d=1009$, $c=257$ and the $55$ shifts of
Corollary~\ref{cor:explicitforest}, unconditionally,
\[
                 \operatorname{Gal}(L_{64}(S)/K)=W_{1009,64}^{55}.
\]
This holds for the same shifts with every integer $c'\ge257$
congruent to $257$ modulo the product of the auxiliary primes below,
using the corresponding targets $c'-s$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:64}]
Use the first $3520$ primes $q\equiv1\bmod1009$ in increasing order.
For each take $k=(q-1)/1009$ and $z_q=a^k\bmod q$ for the least
integer $a\ge2$ giving a value different from one. Thus $z_q$
has order $1009$. Form a matrix with these rows, ordered first
by level and then by increasing shift in its columns. The entry
$e_{q,j,s}\in\mathbb F_{1009}$ is defined by
\[
 z_q^{e_{q,j,s}}=(P_{j-1}^{1009}+s)^k\bmod q .
\]
All bases are nonzero modulo the respective primes. These rows
test any putative relation over $K$, since $q$ splits completely
in $K$ and an $\ell$th root of a unit is a unit. The calculation gives
\[
 \max q=59865989,\qquad
 \operatorname{rank}=3520,\qquad \det=906\bmod1009 .
\]
This implies independence, and Lemma~\ref{lem:frattini} applies.
Every residue in the calculation depends only on $c$ modulo the
corresponding $q$, giving the progression assertion.

Here are details for direct replication. Test $q=1+2018t$ for
$t=1,2,\ldots$ by trial division through $\lfloor\sqrt q\rfloor$.
At each prime tabulate $z_q^e$ for $0\le e<1009$. Start $v=0$,
compute $w=v^{1009}\bmod q$, look up the exponent of $(w+s)^k$
for each shift, and set $v=w+257\bmod q$. Repeat $64$ times.
Use elimination with the first available nonzero pivot in each
column. There is one row swap. Two independent implementations,
one in C++ and one using integer CUDA kernels, give the same
determinant. The row-major checksum, starting at zero and replacing
$u$ by $1000003u+e\bmod2^{64}$ at each entry using representatives
in $[0,1008]$, is $10487232752531579033$.
\end{proof}

\subsection{An analytic bound for the fixed-leaf recurrence}
\begin{lemma}\label{lem:analytic}
For $b=1009$ the recurrence of Corollary~\ref{cor:forestprimes}
satisfies $u_{64}(b)<3\cdot10^{-5}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:analytic}]
Write $u_n=u_n(b)$ and $y_n=1/((b-1)u_n)$ for $n\ge1$.
Then $y_1=b/(b-1)$ and $u_n\le1/b$. For $z>0$ one has
\[
 \frac1z+\frac12+\frac z{12}-\frac{z^3}{720}
 \le \frac1{1-e^{-z}}\le\frac1z+\frac12+\frac z{12}.
\]
Indeed, putting $t=z/2$, subtract $\cosh t$ from
$(1/t+t/3)\sinh t$. The coefficient of $t^{2k}$ multiplied by
$(2k+1)!$ is $4k(k-1)/3$. Replacing $1/t+t/3$ by
$1/t+t/3-t^3/45$ gives $16k(k-1)(4-k^2)/45$. The two signs
prove the inequalities using $2/(1-e^{-z})=1+\coth t$.

Set $w_n=-\log(1-u_n)$, so that
$u_n\le w_n\le b u_n/(b-1)$. Subtract the bounds at $w_n$
from $b$ times the bounds at $bw_n$ and divide by $b-1$.
The recurrence gives
\[
 \frac12+\frac1{12y_n}-\frac1{700 y_n^3}
 \le y_{n+1}-y_n\le\frac12+\frac{0.084}{y_n}.
\]
For the lower estimate the linear term is
$(b+1)w_n/12$ and the subtracted cubic is at most
$(b/(b-1))^7/(720y_n^3)$. For the upper estimate use
$1/(1-e^{-w_n})\ge1/w_n+1/2$ and $(b/(b-1))^3/12<0.084$.

Induction first gives $y_n\ge(n+1)/2$, then summation gives
$y_n\le(n+1)/2+0.001+0.168\log n$. Write
$H_k=\sum_{i=1}^k1/i$. The tangent inequality for reciprocals yields
\[
 \sum_{n=1}^{63}\frac1{y_n}\ge
 2(H_{64}-1)-0.004-0.672\sum_{n=2}^\infty
 \frac{\log n}{(n+1)^2}>6.90 .
\]
Here the series is bounded by $\int_2^\infty(\log t)t^{-2}\,dt
=(1+\log2)/2<0.847$ by integrating on each unit interval.
Convexity of $1/t$ gives $H_{64}\ge H_8+\log8-(1/8-1/64)/2>4.74$,
using $0.693<\log2<0.694$ from the logarithm series at $1/3$.
Also $\sum_{n\ge1} y_n^{-3}\le8\sum_{k\ge2}k^{-3}\le2$.
Consequently
\[
 y_{64}>1+\frac{63}2+\frac{6.90}{12}-\frac2{700}
      >\frac{10^5}{3\cdot1008}.
\]
Taking reciprocals proves the claim.
\end{proof}

\begin{corollary}\label{cor:tiny}
For any one of the maps of Theorem~\ref{thm:64}, among primes $q\equiv1\bmod1009$, the
relative upper density of primes at which the orbit of zero visits
all $55$ targets at positive times is less than $2\cdot10^{-249}$. The same upper
bound holds for simultaneous periodicity and even for the union of
the two events. For $c=257$, if the initial visit to zero is
allowed, the relative upper density for visiting all targets is
less than $6\cdot10^{-245}$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:tiny}]
Outside the finite set of early hits, either event forces a leaf
in every tree at depth $64$. Use the finite Chebotarev computation
of Corollary~\ref{cor:forestprimes} at this depth alone. Its relative
density is $u_{64}(1009)^{55}$. Apply Lemma~\ref{lem:analytic}
and $(3\cdot10^{-5})^{55}<2\cdot10^{-249}$.
With the initial visit allowed for $c=257$, one needs the leaf
condition only for the $54$ prescribed nonzero targets. The product
projects onto their full group, and
$(3\cdot10^{-5})^{54}<6\cdot10^{-245}$ gives the additional bound.
No effective prime threshold or density-zero conclusion follows
from this fixed depth alone.
\end{proof}

\begin{corollary}[Upper density for growing families]\label{cor:growing}
Let $d,h,c,S$ be as in Theorem~\ref{thm:crtforest}. In every reduced
class with $b=\gcd(a-1,d)>1$, the relative upper density of primes
at which the orbit visits every target at positive times is at most
$u_h(b)^{|S|}\le 2^{-|S|}$. The prime limit is taken with $c$ fixed.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:growing}]
The full product at depth $h$ gives the fixed-leaf density by
Corollary~\ref{cor:binomial} with $k=|S|$. Only finitely many primes
divide the earlier entries. Finally $u_h(b)\le u_1(b)=1/b\le1/2$.
\end{proof}

\section{Prescribed families at all depths}\label{sec:tail}
Use $A_n(s)=P_{n-1}^d+s$, $U_n=d^{n-1}\log c$ also for rational
shifts and $d=2$. A witness for $s,n,\ell$ is a prime outside
the support of $d$ and all shift numerators and denominators at
which $A_n(s)$ has positive order prime to $\ell$, and which
divides no earlier entry or other simultaneous entry in the family.
Given the full product through the preceding level, such witnesses
for every $s$ and prime $\ell\mid d$ suffice by the Kummer
argument of Lemma~\ref{lem:witness}.

\begin{lemma}\label{lem:tail}
Suppose $d\ge2$, $c\ge2X$, $X\ge2$, and $S$ consists of $r$
distinct nonzero rational shifts of height at most $X$ in absolute
numerator and positive denominator. For $n\ge2$ let $E_n(s)$
sum the logarithms of distinct primes in the numerator of $A_n(s)$
forbidden by the support or collision restrictions above. Then
\[
                     E_n(s)\ll_d r d^{-n/2} U_n.
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:tail}]
The support of $d$ and the shifts costs $O_d(r\log c)$, as do
same-level intersections by subtraction of two shifts.
Through level $\lfloor n/2\rfloor$ sum the logarithms of the
absolute numerators, at most $O_d(r d^{\lfloor n/2\rfloor-1}\log c)$
in total by the orbit estimates. For $n/2<m<n$, a remaining
prime common with $A_m(t)$ divides the numerator of
$f^{n-m}(c-t)-(c-s)$. This difference is positive since
$f(c/2)>3c/2$ for $c\ge4$. Its logarithmic height is
$O_d(d^{n-m}\log c)$ by iteration of the elementary rational
height bound in the proof of Theorem~\ref{thm:rat}.
Summing this geometric progression proves the assertion.
\end{proof}

\begin{theorem}\label{thm:slow}
Let $d\ge3$ be fixed. Under rational $abc$, every fixed family
as in Theorem~\ref{thm:prescribed} has full product at all depths
for every sufficiently large $c$. More generally let $r,X,S$
vary with $c$ subject to the same private prime and height
conditions. With $\nu=3$ for odd $d$, $\nu=4$ otherwise, it
suffices that
\[
 r^{2\nu+3}\log(2r)(r^2+\log X)=o(\log\log c).
\]
For instance one may prescribe the first
$\lfloor(\log\log c)^\alpha\rfloor$ primes not dividing $d$ for
any $0<\alpha<1/(2\nu+5)$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:slow}]
Put $s=a/b$ in lowest terms, $b>0$, and
$N=bP_{n-1}^d+a$. Here $\log X=o(\log c)$, so
$\log N=(1+o(1))U_n$ uniformly for $n\ge2$.
If the witness for $\ell\mid d$ is missing, then
\[
 \log\operatorname{rad}(N)
 \le \ell^{-1}\log N+(1-\ell^{-1})E_n(s).
\]
Apply $abc$ to $bP_{n-1}^d+a=N$ after dividing by the common
divisor, at most $X$, and moving a negative $a$ to the other side.
The first two radicals together cost at most
$\log P_{n-1}+2\log X$. Thus
\[
  E_n(s)/U_n\ge 1-\ell/(d(\ell-1))-o(1)
                      \ge 1-2/d-o(1),
\]
uniformly by first taking a fixed exponent loss and then making
it arbitrarily small. By Lemma~\ref{lem:tail} there are no failures
above $h=\lceil 2\log_d(2r)\rceil+C_d'$ with a sufficiently large
fixed integer $C_d'$. For the initial levels $D=d^{h-1}=O_d(r^2)$,
and the displayed growth assumption gives~\eqref{eq:effect}.
Theorem~\ref{thm:prescribed} therefore supplies the product through
$h$ and induction completes the proof. The example follows from
the prime number theorem.
\end{proof}

\subsection{A sharp depth-two obstruction in degree two}
Take $d=2$, so $K=\mathbb Q$. For each fixed positive integer
$s$, write $F_s(X,T)=(X^2+T)^2+s$. On
$\mathbb P^1_X\times\mathbb P^1_T$ take the reduced divisor
consisting of the closure of $F_s=0$ and the two lines at
infinity. On a smooth projective log resolution $Y$ take the
reduced total transform $B$. We need the following truncated
surface inequality, denoted by $(V_s)$. For an ample divisor $L$
on $Y$, each $\epsilon>0$ and rational points $Q$ off a proper
closed set including $B$, assume
\begin{equation}\label{eq:surf}
 h_{K_Y+B}(Q)\le N^{(1)}(B,Q)+\epsilon h_L(Q)+O_\epsilon(1).
\end{equation}
Here $K_Y$ is a canonical divisor and the counting function sums
$\log q$ once per prime of intersection outside a fixed finite
set. Heights are absolute logarithmic heights. The surface
can be chosen once for each $s$, independently of $c$ and depth.

\begin{theorem}\label{thm:quadreduce}
Fix an integer $L_0\ge9$ and a nonempty subset $S$ of the integers
in $[L_0,2L_0]$ with the classes $-s$ independent modulo rational
squares. Consider $X^2+c$ with targets $c-s$.
\begin{enumerate}
\item Unconditionally, for any fixed $h\ge2$ and all sufficiently
large $c$, the full product through depth $h$ is equivalent to
independence of the $2|S|$ classes
\[
                  -s,\quad c^2+s\qquad(s\in S)
       \quad\text{in }\mathbb Q^\times/\mathbb Q^{\times2}.
\]
The threshold for $c$ may depend on $h$.
\item Under $(V_s)$ for $s\in S$, the same criterion decides
the full product at all depths with a single threshold for $c$.
\item The class test fails for $O_S(\log(2B_0))$ integers
$1\le c\le B_0$. For $S=\{13,14\}$ it fails for
$\gg\log B_0$ such integers.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:quadreduce}]
By Lemma~\ref{lem:frattini} the indicated classes decide the
product at depth two, including the sign at level one. For
large $c$ the trees are regular and disjoint as before.

\smallskip\noindent\emph{The fixed initial levels.}
Put $G_{j,s}(T)=P_{j-1}(T)^2+s$ for $j\ge2$,
where $P_{i+1}(T)=P_i(T)^2+T$, $P_0=0$.
All roots are simple. Indeed any root $\tau$ is an algebraic
integer, $P_{j-1}(\tau)\ne0$ and $P_{j-1}'(\tau)$ reduces to one
at every prime above two. The polynomials are pairwise coprime.
If $G_{j,s}(\tau)=0$ in $\mathbb C$ then
$|P_{j-1}(\tau)|=\sqrt{s}$, so $|\tau|\le\sqrt{s}$ since
for $|\tau|>2$ the orbit has strictly increasing modulus
from the first step onwards. Thus
\[
   |P_j(\tau)|=|\tau-s|\ge s-\sqrt{s}>\sqrt{2L_0}.
\]
All later moduli increase strictly since this last modulus
exceeds both two and $|\tau|$. This excludes a common root with
a later polynomial. At the same level subtraction suffices.

For any fixed $h$ and $3\le j\le h$, failure to find a prime of
odd order outside the support of $2\prod_{s\in S}s$ and the
finitely many nonzero pairwise resultants through $h$ gives
$G_{j,s}(c)=b y^2$ with $b$ in a fixed finite set of squarefree
integers. These equations have effectively bounded integral
solutions by~\cite[Theorem~2.2]{BEG}, since the degrees are at
least four and the polynomials are squarefree. This supplies
all required witnesses above depth two for large $c$ at fixed
$h$, proving (i).

\smallskip\noindent\emph{A surface estimate uniform in depth.}
The two affine components over $\overline{\mathbb Q}$ of $F_s=0$
are disjoint smooth graphs, so resolve only over the boundary.
The closure has bidegree $(4,2)$. Adding the two lines at
infinity and the canonical class $(-2,-2)$ gives $(3,1)$.
All exceptional divisors are vertical over the $T$-line, since
one resolves by blowing up points over finitely many fibres.
Each is bounded as an effective divisor by the pullback of a
fixed sum of fibres. Thus at the lift of an affine pair of positive
integers $(x,c)$ outside these fibres,
\[
 h_{K_Y+B}=3\log x+O_s(\log c+1),\qquad
 h_L=O_s(\log x+\log c+1).
\]
Indeed the difference in the first divisor class from the
pullback of $(3,1)$ is supported on the exceptional divisors.
Their heights are bounded below off their supports and above
by the fibre heights up to a constant. The same comparison
applies to $L$ by the divisor class formula for point blowups.
Outside a fixed set of primes the resolution is an isomorphism
over the affine chart, so $N^{(1)}(B,Q)\le
\log\operatorname{rad}(F_s(x,c))+O_s(1)$.

The image of the exceptional set in~\eqref{eq:surf} is proper,
as the projection is birational and projective. In the affine
chart it lies in the zero set of a nonzero polynomial in $X,T$.
For all large positive $c$ its leading coefficient in $X$
at $T=c$ is nonzero, and the univariate root bound gives
$x\ll_s c^{M_s}$ for its positive roots, with constants depending
also on the chosen loss. Choose $\epsilon$ sufficiently small
that the coefficient loss on $\log x$ is at most $1/4$.
Taking $x=P_{n-2}(c)$, with $\log x\ge2^{n-3}\log c$, we
therefore have for all large $n$ and all large $c$ independently
\[
 \log\operatorname{rad}(A_n(s))\ge
            \tfrac{11}4\log x-O_s(\log c+1).
\]
Since $A_n(s)=(x^2+c)^2+s$, its logarithm is $4\log x+O_s(1)$.
A missing odd-order witness gives an upper bound of
$2\log x+\tfrac12 E_n(s)+O_s(1)$. Lemma~\ref{lem:tail}
makes $E_n(s)/\log x=O_S(2^{-n/2})$. Increasing the fixed
cutoff on $n$ gives a contradiction. Apply (i) up to that cutoff
and induct to obtain (ii).

\smallskip\noindent\emph{The exceptional coefficients.}
Any class relation must involve some $c^2+s$. At each prime
outside the fixed support of all shifts and their nonzero
differences, that entry has even valuation since none of the
other entries can share the prime. Thus $c^2+s=b y^2$ for one
of finitely many positive squarefree $b$. The case $b=1$ is
bounded by factoring $y^2-c^2$. Otherwise take $y>0$ and
order the values $z=c+y\sqrt b$ increasingly. Each has norm
$-s$. The ratio $R>1$ of two successive values has norm one
and trace in $s^{-1}\mathbb Z$. Hence $R+1/R\ge2+1/s$,
giving a fixed geometric gap and the upper bound.
For the asserted pair the first classes are independent, but
\[
 c+y\sqrt{182}=(13+\sqrt{182})(27+2\sqrt{182})^j,\qquad j\ge0,
\]
gives $c^2+13=182y^2$ since the second factor has norm one.
This is a dependence with the two first classes at a logarithmic
number of coefficients, proving sharpness.
\end{proof}

\section{Independent inverse trees for every large parameter}
\label{rCsec}
Return to integer shifts and allow $d=2$. Throughout this section
$X=c\ge2$, $H=\log X$, $E_n=d^{n-1}$ and $U_n=E_nH$. Define
\[
 R_d(c)=\max\left\{|S|:\ S\subseteq[1,c]\cap\mathbb Z,\
 \operatorname{Gal}(L_n(S)/K)=W_{d,n}^{|S|}\ \text{for every }n\ge1\right\}.
\]
Independence of the first-level classes requires a subgroup of
order $d^{|S|}$ inside the subgroup generated by $-1$ and the primes
up to $c$ modulo $d$th powers. Thus $R_d(c)\le1+\pi(c)$.
We write (S) for \eqref{eq:forestdef}. The other two inputs are
stated separately.

\begin{hypothesis}[Truncated product inequality, V]\label{hyp:V}
For each fixed $m\ge1$ and each $\xi>0$ there is a nonzero
$G\in\mathbb Q[Z_1,\ldots,Z_m]$ such that for reduced
$z_i=u_i/v_i\in\mathbb Q\setminus\{0,1\}$, $v_i>0$,
\[
 (1-\xi)\sum_{i=1}^m h(z_i)
 \le\log\operatorname{rad}\left(\left|\prod_{i=1}^m b(z_i)\right|\right)
 +O_{m,\xi}(1)\qquad(G(z_1,\ldots,z_m)\ne0),
\]
where $b(z_i)=u_i v_i(u_i-v_i)$ and $h(z_i)=\log\max(|u_i|,v_i)$.
\end{hypothesis}

This is the form for a product of lines marked at $0,1,\infty$.
A prime in several coordinates is counted once on the right.
It is distinct from the surface input \eqref{eq:surf}.

\begin{hypothesis}[Elliott--Halberstam for prime moduli, EH]\label{hyp:EH}
For every $0<\delta<1$ and $B>0$,
\[
 \sum_{q\le X^{1-\delta}\ {\rm prime}}\max_{(a,q)=1}
 \left|\pi(X;q,a)-\frac{\operatorname{li}(X)}{q-1}\right|
 \ll_{\delta,B} X(\log X)^{-B},
\]
where $\pi(X;q,a)$ counts primes $s\le X$ with $s\equiv a\pmod q$.
\end{hypothesis}

\begin{theorem}[Prime shifts at all depths]\label{rCmain}
Put $L_d=\liminf_{c\to\infty}R_d(c)/\pi(c)$.
\begin{enumerate}
\item Under rational $abc$, for all sufficiently large degrees,
$L_d\ge1-O((\log d)/d)$. The same conclusion follows from (S)
alone for sufficiently large $d$ coprime to six.
\item Under (EH) and rational $abc$, $L_d>0$ for every $d\ge3$,
and $L_d\ge1-O(1/d)$ as $d\to\infty$.
\item Under (EH) and (V), $L_2>0$.
\end{enumerate}
All these lower bounds use only prime shifts. The constants in the
large-degree estimates are absolute for the indicated fixed inputs.
The limit in $c$ is taken first.
\end{theorem}

\subsection{The mean contribution of small primes}
We first allow arbitrary integer centers $N$. The average here is
over prime shifts, with $N$ fixed. In sums over prime divisors the
letter $q$ always denotes a prime.

\begin{lemma}[Uniform derivative estimate]\label{lem:phase}
Put $e(y)=\exp(2\pi i y)$ and suppose
\[
 \begin{gathered}
 2\le r\le1+H^{1/3}/(\log H)^{2/3},\qquad
 1\le\omega<2,\qquad \omega/r\le3/4,\\
 10^{-8}(\log H)^2/H\le\lambda\le10^{-6}r^{-3},
 \end{gathered}
\]
where $r$ is integral. Let $J$ be an interval of length at most $X$,
$T=\lfloor X^{(\omega-0.05)/r}\rfloor$, and $F$ real and $C^r$ on
$J+[0,T]$. If
\[
 X^{-\omega-0.01}\le |F^{(r)}(x)|/r!\le X^{-\omega+0.01}
 \quad(x\in J+[0,T]),
\]
then uniformly in these parameters
\begin{equation}\label{rCphase}
 \left|\sum_{n\in J\cap\mathbb Z} e(F(n))\right|\ll X^{1-1000\lambda}.
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:phase}]
This argument uses the Taylor coefficient boxes of
Heath-Brown~\cite[\S\S2--3]{HB},
with an older mean value bound whose constants are explicit in the
degree. Average the sum over translations by $1\le v\le T$ at cost $O(T)$.
Taylor expansion after degree $k=r-1$ contributes $O(X^{0.96})$ to
the averaged sum, since the error per term is
$O(T^r X^{-\omega+0.01})=O(X^{-0.04})$. We are left with the average of polynomial sums
in $v$, with coefficients $a_j(n)=F^{(j)}(n)/j!$, $1\le j\le k$.

Let $\nu(\alpha)$ count the $n$ in the sum for which
$\|a_j(n)-\alpha_j\|_{\mathbb R/\mathbb Z}\le T^{-j}$ for every $j$.
The common box volume on the torus is $V_0=2^k T^{-k(k+1)/2}$.
Thus $\int\nu\le 2X V_0$, and $\|\nu\|_\infty\le X^{0.86}$.
Indeed $a_k$ is monotone, with absolute derivative between
$X^{-\omega-0.01}$ and $X^{-\omega+0.02}$. It crosses $O(X^{0.02})$ integer translates
of an interval of length $2T^{-k}$, each giving at most
$1+2T^{-k}X^{\omega+0.01}$ integers.
Here $\omega\ge1$, $\omega/r\le3/4$ and
$T^k=X^{(\omega-0.05)(1-1/r)+o(1)}$.
Since $r^3\log(2r)\ll H/\log H$ and
$\lambda H\gg(\log H)^2$, the factors depending on $r$ below
can be absorbed uniformly.

For $S(\alpha,w)=\sum_{1\le v\le w} e(\sum_{j\le k}\alpha_jv^j)$,
partial summation within a box bounds the original polynomial sum
by
\[
 |S(\alpha,T)|+O(k^2/T)\int_0^T |S(\alpha,w)|\,dw .
\]
The derivative of the difference polynomial with coefficients reduced
modulo one is at most $\sum_{j\le k}j/T$ there.
For $b=10r^2k$, Stechkin's bound as recorded by
Ford~\cite[(1.6) and the following display]{Ford},
gives for $w\le T$
\[
 \int |S(\alpha,w)|^{2b}d\alpha
 \le \exp(O(r^3\log(2r)))\, T^{2b-k(k+1)/2+0.001}
 \le X^{0.01}V_0 T^{2b}.
\]
In that estimate the excess is at most
$k^2(1-1/k)^{10r^2}/2$ for $k\ge2$. For $k=1$ use the equation
of equal sums directly. By our bound on $r$,
$\exp(O(r^3\log(2r)))=X^{o(1)}$ uniformly.
Averaging over each box, summing over $n$ and using
H\"older with weight $\nu$, the contribution after division by $T$
is bounded by
\[
 \frac{O(1+k^2)}{V_0T}
 (2X V_0)^{1-1/(2b)}
 (X^{0.86}X^{0.01}V_0T^{2b})^{1/(2b)}
 \ll (1+k^2) X^{1-0.13/(2b)}.
\]
This proves \eqref{rCphase}, since $b\le10r^3$ and
$\log(1+k^2)=o(\lambda H)$ uniformly.
\end{proof}

\begin{lemma}[Two simultaneous primality conditions]\label{lem:pairs}
Suppose $2\le D\le H^{1/8}$, $X^D\le N\le(3X)^D$,
$r=\lceil D\rceil$, $\lambda=10^{-6}r^{-3}$ and
$0<\delta\le\lambda^2$. For $I=(X^{1-\delta},X]$,
\[
 \#\{(q,s):q,s\text{ prime},\ q\in I,\ s\le X,\ q\mid N+s\}
 \ll \frac{\delta X}{\lambda^2 H}+X^{1-80\lambda}.
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:pairs}]
Let $\omega=r+1-D$. Then $1\le\omega<2$ and $\omega/r\le3/4$.
For integers $1\le h\le X^{2\lambda}$, $0\le u<h$,
$1\le t\le X^{100\lambda}$ and $K_0\in\{N,N+X\}$, set
\[
 J=\{x:u+hx\in I\},\qquad F(x)=\frac{tK_0}{h(u+hx)}.
\]
On $J+[0,T]$, with $T$ as in Lemma~\ref{lem:phase}, one has
\[
 X^{-\omega-0.01}\le\frac{|F^{(r)}(x)|}{r!}
  =\frac{tK_0h^{r-1}}{(u+hx)^{r+1}}\le X^{-\omega+0.01}.
\]
Indeed $(r+1)\delta+(100+2r)\lambda<0.001$, $3^D=X^{o(1)}$
and $X^{1-\delta}<u+hx\le2X$. Thus \eqref{rCphase} applies.

Consider integer pairs $(q,m)$ with $q\in I$ and $N<qm\le N+X$,
temporarily without primality conditions. For any pair of residues
$(u,v)\bmod h$ as above, the count restricted to $(q,m)\equiv(u,v)\pmod h$ is
\[
 \frac{Z}{h^2}+O(X^{1-99\lambda}),\qquad
 Z=X\log(X/X^{1-\delta})=\delta XH .
\]
Indeed for $q\equiv u$ take the difference of floors of
$K_0/(hq)-v/h$ at $K_0=N+X,N$. The linear contribution is
$\sum_{q\equiv u,\ q\in I} X/(hq)=Z/h^2+O(X^\delta)$.
The sawtooth errors are bounded by the Erd\H os--Tur\'an discrepancy
inequality through frequency $\lfloor X^{100\lambda}\rfloor$
and \eqref{rCphase}, since the sawtooth has bounded variation.
For squarefree $h$ the restriction $h\mid q(qm-N)$ therefore has count
\[
 g(h)Z+O(X^{1-90\lambda}),\qquad
 g(h)=\prod_{p\mid h}(2p-1)/p^2.
\]
Modulo $p$, one has all $p$ possibilities when $q=0$ and exactly
one $m$ for each nonzero $q$, independently of $N$.

Sieve with squarefree $a\le z=X^\lambda$, putting
$g_1(a)=\prod_{p\mid a}g(p)/(1-g(p))$ and
$G_1=\sum_{a\le z}^{\rm sf}g_1(a)$. Choose real weights by inversion
from $\sum_{a\le z,\ r\mid a}^{\rm sf}\lambda_a g(a)=
\mu(r)g_1(r)/G_1$. Then $\lambda_1=1$, $|\lambda_a|\le1/g(a)\le a$,
and the quadratic form with entries $g([a,b])$ is $1/G_1$ on
these weights, by expanding $1/g((a,b))$ as the sum of $1/g_1(r)$
over common divisors $r$. Squaring the sum of the weights over the
divisors of $q(qm-N)$ majorizes the indicator of having no prime
factor $\le z$. This bounds its count by
$Z/G_1+O(z^4 X^{1-90\lambda})$.
Now $g_1(p)\ge2/p$, so $G_1\gg(\log z)^2$ by counting coprime
squarefree pairs $i,j\le\sqrt z$ with weight $1/(ij)$. Indeed
the relative harmonic mass avoiding $p^2\mid i$, $p^2\mid j$
and $p\mid(i,j)$ for all $p\le B$ tends to
$\prod_{p\le B}(1-3/p^2+2/p^3)$ for fixed $B$.
The excluded tail costs at most $3\sum_{p>B}p^{-2}$, and the
infinite product is positive. Prime shifts $s\le z$ add at most
$O(Dz)$ pairs since their translates have $O(D)$ prime divisors
in $I$. This proves the claimed pair estimate.
\end{proof}

\begin{lemma}[Mean logarithmic weight]\label{rCmass}
For $D\ge2$, $X^D\le N\le(3X)^D$, put
\[
 M(N,X)=\frac1{\pi(X)}\sum_{s\le X\ {\rm prime}}
              \sum_{q\le X,\ q\mid N+s}\log q.
\]
Uniformly in $N,D$ one has $M(N,X)\ll H\log(2D)$.
For each fixed $D$, under (EH), $M(N,X)=(1+o(1))H$
uniformly in $N$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{rCmass}]
For $q\mid N$ the only possible $s$ is $q$, costing $O(\min(X,DH))$
in the unnormalized sum by the prime number theorem and the size of $N$. For $q\nmid N$
the Brun--Titchmarsh bound $2X/((q-1)\log(X/q))$ up to $X/2$ and
trivial counting above $X/2$ give $M(N,X)\ll H\log H$ by
partial summation. This suffices if $D>H^{1/8}$, since then $\log H<8\log D$.
More precisely, for $H^{-1}\le\delta\le 1/2$, the contribution from
$q\le X^{1-\delta}$ is
\[
 \ll H\big(1+\log(1/\delta)\big),
\]
using $\sum_{q\le u}(\log q)/(q-1)=\log u+O(1)$.

For $2\le D\le H^{1/8}$ use the parameters of Lemma~\ref{lem:pairs}.
After multiplying by $H/\pi(X)$, the endpoint contribution to
$M(N,X)$ is $O(\delta H/\lambda^2)+o(1)$.
Taking $\delta=\lambda^2$ proves the first assertion.
For fixed $D$, take $\delta>0$ arbitrarily small and fixed.
By (EH), the other primes contribute
$(1-\delta+o(1))H$ by the prime number theorem and Mertens' estimate.
The exclusion of $q\mid N$ from the main term costs $O_D(\log H)$
by splitting at $H^2$ and using $\log N=O_D(H)$. Letting $\delta$ tend to zero proves
the second assertion.
\end{proof}

\subsection{A consequence for smooth numbers among prime translates}
Multiplicity matters when a whole translate might be smooth.
Write $(u)_+=\max(u,0)$ and
$\mathcal S_X(y)=\prod_{q\le X}q^{v_q(y)}$ for the full $X$-smooth
part of a positive integer $y$.
Let $P^+(u)$ denote the largest prime divisor of $u>1$.

\begin{corollary}[Smooth translates and repeated factors]\label{rCsmoothtranslate}
Put $H=\log X$. For an integer $N$ satisfying
\[
 X^2\le N\le\exp\!\left(\frac{H^{4/3}}{(\log H)^{2/3}}\right),
\]
set $D=(\log N)/H$. Unconditionally, uniformly in $N$,
\[
 \frac{\#\{s\le X:\ s\ {\rm prime},\ P^+(N+s)\le X\}}{\pi(X)}
       \ll\frac{\log(2D)}D.
\]
More generally, for $0<a\le1$ the full $X$-smooth part of $N+s$
is at least $(N+s)^a$ for at most an $O(\log(2D)/(aD))$ fraction
of the prime shifts. Under (EH) and for fixed $D$ the respective
upper bounds are $1/D+o(1)$ and $1/(aD)+o(1)$ for fixed $a$.

In the same range the extra logarithmic weight from multiplicities
satisfies, unconditionally and uniformly in $N$, for every fixed $A>0$,
\[
 \frac{1}{\pi(X)}
 \sum_{s\le X\ {\rm prime}}\sum_{q\le X}
      (v_q(N+s)-1)_+\log q
 =\sum_{q\nmid N}\frac{\log q}{(q-1)^2}+O_A(H^{-A}).
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{rCsmoothtranslate}]
We first prove the formula for multiplicities by counting
$q^j\mid N+s$ with $j\ge2$, each with weight $\log q$.
Put $r=\lceil D\rceil$, $\omega=r+1-D$, $\lambda=10^{-6}r^{-3}$
and $\delta=\lambda$, so $\delta H\gg(\log H)^2$.
For $q\mid N$ there is only $s=q$, giving total extra cost
$O(D^2H^2)$ before normalization by $\pi(X)$.
We may therefore restrict to $q\nmid N$.
For $q^j\le K=H^{4A+4}$ the Siegel--Walfisz
theorem gives the normalized contribution
\[
 \sum_{\substack{q\nmid N,\ j\ge2\\ q^j\le K}}
       \frac{\log q}{\varphi(q^j)}+O_A(H^{-A}).
\]
Indeed, the error per reduced class before normalization can be
taken to be $O_A(XH^{-5A-8})$, and there are at most $K$ classes.
For $K<q^j\le\sqrt X$ Brun--Titchmarsh bounds the normalized
contribution by a constant times
\[
 \sum_{\substack{j\ge2\\ q^j>K}}\frac{\log q}{\varphi(q^j)}
 \ll K^{-1/4}\sum_{q,\ j\ge2}(\log q)q^{-3j/4}
 \ll K^{-1/4}.
\]
This also bounds the error in extending the main term to all
powers, since $\sum_{j\ge2}1/\varphi(q^j)=1/(q-1)^2$.

For $q\le X^{1-\delta}$ and $\sqrt X<q^j\le N+X$, use the
unnormalized bound $X/q^j+1$ for each class. The first term costs
$O(X^{7/8})$ in total by the same convergent series.
The unit terms cost $O(DH X^{1-\delta})$ since the sum of the
weights over $j$ for a fixed $q$ is at most $\log(N+X)$.
Both contributions are $O_A(H^{-A})$ after normalization.

It remains to count $q>X^{1-\delta}$ up to $X$ for which
$q^2\mid N+s$ for some $s\le X$.
For $D\le5/2$ the integer $m=(N+s)/q^2$ is at most $2X^{1/2+2\delta}$,
and for each $m$ the spacing $m(2q+1)>2\sqrt{mN}\ge2X$
allows at most one $q$. For $D>5/2$ use Lemma~\ref{lem:phase} with derivative order $r-1$
and $F(x)=tN/x^2$ on $(X^{1-\delta},X]$, $1\le t\le X^{100\lambda}$.
Indeed, on the extended interval,
\[
 \frac{|F^{(r-1)}(x)|}{(r-1)!}=\frac{rtN}{x^{r+1}}
       \in[X^{-\omega-0.01},X^{-\omega+0.01}].
\]
Here $\omega/(r-1)\le3/4$ (for $r=3$ use $D>5/2$) and
$10^{-8}(\log H)^2/H\le\lambda\le10^{-6}(r-1)^{-3}$ for large $X$.
By Erd\H os--Tur\'an the number of integers $q$ in this range with
$\|N/q^2\|_{\mathbb R/\mathbb Z}\le X^{-1+2\delta}$ is
$O(X^{2\delta}+X^{1-99\lambda})$.
In both ranges each such $q$ has at most one $s$ and costs
$O(DH)$ including all its powers. Since $\lambda H\gg(\log H)^2$,
the normalized contribution is $O_A(H^{-A})$. This proves the
formula for multiplicities.

The main term in that formula is bounded by an absolutely
convergent series. Hence the mean logarithm of the full $X$-smooth
part is $M(N,X)+O(1)$. Apply Lemma~\ref{rCmass} and Markov's
inequality with threshold $aDH\le a\log(N+s)$. Taking $a=1$
gives the assertion for smooth translates.
\end{proof}

\subsection{Simple prime divisors of the critical entries}
Iteration gives
$X^{E_n}\le P_{n-1}^d\le(2X)^{E_n}$ and
$\log A_n(s)=U_n+O(E_n)$ uniformly for $1\le s\le X$.
Here $d\ge2$ is arbitrary.

\begin{lemma}[Two consecutive critical ratios and a finite initial range]\label{rCbinary}
Assume (V) for $m=2$. For all sufficiently large $X$ and
$n\ge n_0$, uniformly for every $1\le s\le X$,
\[
 \sum_{v_q(A_n(s))=1}\log q\ge 0.4 U_n.
\]
Under (V) in all fixed dimensions, for every fixed $N_0$ and
$0<\eta<1/10$, outside $O_{N_0,\eta}(X^{1-\eta/8})$ shifts the
same bound with $1-\eta$ in place of $0.4$ holds simultaneously
at $2\le n\le N_0$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{rCbinary}]
Take $\xi=1/100$ and
\[
 z_1=P_{n-2}^d/P_{n-1},\qquad z_2=P_{n-1}^d/A_n(s).
\]
They satisfy $z_2=1/(1+u(1-z_1)^d)$ with $u=s/c^d$.
Substituting this last expression for the second variable of $G$
and clearing denominators gives a nonzero polynomial in $z_1,u$,
since the rational substitution has a rational inverse.
Only finitely many $u$ make this an identity in $z_1$. They are
avoided for large $c$ because $0<u\le1/c$.
After clearing the remaining denominators the polynomial in $z_1$
has integral coefficients of size $O(c^A)$ for a fixed $A$.
The rational root theorem bounds the denominator of any rational
root accordingly. The reduced denominator of $z_1$ is
$P_{n-1}/c$ (as $c\mid P_{n-2}$ for $n\ge3$), exceeding this bound
for all sufficiently large $n$ and $c$.

Now $h(z_1)+h(z_2)\ge((1+1/d)E_n-2)H$, whereas the product radical
divides the radical of $P_{n-2}P_{n-1}cs A_n(s)$.
In particular $P_{n-1}$ is charged only once. Thus
\[
 \log\operatorname{rad} A_n(s)\ge
 (1-1/d^2-(1+1/d)\xi)U_n-O(H+E_n).
\]
For every $y>0$,
\[
 \sum_{v_q(y)=1}\log q\ge 2\log\operatorname{rad} y-\log y
\]
by comparing each valuation. The coefficient of $U_n$ obtained
for $y=A_n(s)$ is at least $1-2/4-3\xi=0.47$ before errors.
Since $(H+E_n)/U_n=1/E_n+1/H$, fixed lower bounds on $n$ and $X$
give the first claim.

For the finite range take $x=P_{n-1}^d$ and
$\sigma=1-\eta/4$. In an interval of length $x^{\eta/8}$ among
$y=x+s$ with $\operatorname{rad}y\le y^\sigma$, fix $y_0$ and
take $m$ other entries $y_i$ with repetitions allowed among them.
For $z_i=y_i/y_0$, $g_i=(y_i,y_0)$, the height sum is at least
$m\log x-\sum\log g_i$, and the log radical of the marked product
is at most
$(m+1)\sigma\log(2x)+m(\eta/8)\log x-\sum\log g_i$.
Indeed each $b(z_i)$ has its prime divisors among those of
$y_0y_i |y_i-y_0|/g_i$, and the radical counts $y_0$ only once.
With $\xi=\eta/16$ and an integer $m>16/\eta$, the excess of
the left side of (V) over the logarithmic radical is at least
\[
 (m\eta/16-\sigma)\log x+\xi\sum_i\log g_i-O_m(1),
\]
which tends to infinity. Thus $G$ vanishes on the whole Cartesian
power of the ratios $y/y_0$ with $y\ne y_0$. A nonzero polynomial
of degree $k$ cannot vanish on a Cartesian power of more than $k$
distinct numbers, by induction on the number of variables.
There are at most $1+\deg G$ exceptional entries per interval.
The number of intervals is $O(1+Xx^{-\eta/8})=O(X^{1-\eta/8})$.
For the remaining entries $2\log\operatorname{rad} y-\log y>
(1-\eta/2)\log y$. Sum the exceptional counts over the fixed levels.
\end{proof}

\subsection{Selection with a small loss in large degree}
For $h\mid d$ prime call $q$ an available prime for $(s,n,h)$ if
$q>X$ and $h\nmid v_q(A_n(s))$.

\begin{lemma}[Intersections of two orbits]\label{lem:interference}
For $1\le s,t\le X$,
\begin{equation}\label{rCcross}
 \sum_{1\le m<n}\sum_{q\mid\gcd(A_n(s),A_m(t))}\log q
 \ll H d^{(n-1)/2}
\end{equation}
with an absolute constant. For fixed $d,n$ at most $O_{d,n}(1)$
shifts $s$ have a common prime $q>X$ at levels $m<n$ and $n$
of their own tree.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:interference}]
For $m<n$ a common prime of
$A_n(s)$ and $A_m(t)$ divides
$f^{n-m}(\beta_t)-\beta_s>0$, at most $P_{n-m+1}$.
As $A_m(t)\le P_m$, each inner sum is at most
$2H\min(d^{m-1},d^{n-m})$. Splitting at $m=(n+1)/2$
and summing the two geometric series proves \eqref{rCcross}.
For bounded levels a prime $q>X$ interfering within one shift divides a nonzero
difference $P_n-P_m$. Thus at most $O_{d,n}(1)$ shifts have such
an interference at level $n$, since each of these primes captures
at most one shift there.
\end{proof}

\begin{lemma}[Selection by disjoint sets]\label{rCpack}
Let $\mathcal T$ be a set of prime shifts $d<s\le X$. Suppose
for some fixed $\tau>0$ that for each $s\in\mathcal T$, $n\ge2$
and prime $h\mid d$, the available primes have total log weight at
least $\tau U_n$.
If $|\mathcal T|\gg_d\pi(X)$ then $R_d(c)\gg_{d,\tau}|\mathcal T|$
for large $X$. For sufficiently large $d$ one may retain a fraction
$1-O_\tau(1/d)$ of $\mathcal T$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{rCpack}]
For fixed $d$, remove $O_{d,\tau}(1)$ shifts to avoid earlier levels
of the same tree at bounded levels. At the remaining, sufficiently
high levels \eqref{rCcross} for $t=s$ spends at most $\tau U_n/2$.
Thus in every case primes of weight at least $\tau U_n/2$ remain.
For each of these primes record the set of other shifts $t$
containing the prime at some level $m<n$. Each set has at most $n-1$
members, since $q>X$ can hit at most one shift per level.
An empty set supplies a witness regardless of the selection.
Otherwise greedily pack disjoint sets, each time erasing all
intersecting sets. Each erased prime divides an earlier entry
of one of at most $n-1$ shifts in the chosen set.
By \eqref{rCcross} each step costs at most
$C n H d^{(n-1)/2}$ in log weight. Hence there are at least
$M_n=\max(1,\tau d^{(n-1)/2}/(2Cn))$ disjoint sets.

Retain each shift independently with probability $\rho$. Given that
$s$ is retained, the probability that all its available witnesses
are blocked at this $n,h$ is at most
$[1-(1-\rho)^{n-1}]^{M_n}$, since events of missing disjoint
sets are independent. For $\rho$ small the sum over $n,h$
is less than $1/2$, by dominated convergence using
$\exp(-M_n(1-\rho_0)^{n-1})$ with $(1-\rho_0)\sqrt d>1$.
Delete all failed shifts. The expected number remaining is at least
$\rho/2$ times the size before sampling.

For the sharper large-degree assertion, instead first remove from
consideration all primes at level $n$ hitting any shift of the original
$\mathcal T$ at any level $m\le n-k_n$, where
$k_n=1+\lfloor(n-2)/4\rfloor$. The total log weight thus lost
over $s\in\mathcal T$ is at most
\[
 \sum_{t\in\mathcal T}\sum_{m\le n-k_n}\log A_m(t)
 \le 4|\mathcal T| U_n d^{-k_n}.
\]
Indeed primes above $X$ cannot hit two shifts at level $n$.
Discard shifts losing more than $\tau U_n/4$ at any $n$.
The union costs $O_\tau(|\mathcal T|/d)$, since
$\sum_{n\ge2}d^{-k_n}=4/(d-1)$. This test is independent of $h$.
Further removing self-interference costs at most $\tau U_n/4$
for all $n\ge2$ by \eqref{rCcross} when $d$ is large.
Now each blocking set has size at most $k_n-1$.
Use the same packing, with $\rho=1-1/d$. For $n\le5$ there is no
blocking set left. For $n\ge6$ the conditional probability of failure
is at most $\exp(-\tau d^{n/4}/(2Cn))$.
Its sum over $n$ and the at most $\log_2 d$ distinct $h$ is
$O_\tau(1/d)$, proving the asserted retention rate.

In either construction the remaining shifts have, for each $n,h$,
a witness avoiding every earlier entry of all remaining trees and
every other entry at the same level. The first-level classes
are independent by valuation at each distinct prime $s>d$,
unramified in $K$. Lemma~\ref{lem:witness} gives the full product.
\end{proof}

\subsection{Mean bounds and the small degrees}
For integer shifts $1\le s\le X$ and $2\le Z\le X$ set
\[
 D_n(s;Z)=\sum_{q\le Z,\ q\mid A_n(s)}\log q,\qquad
 D_n(s)=D_n(s;X)
\]
as in Section~\ref{sec:forest}.
Bars denote averages over all prime shifts $s\le X$. By
Lemma~\ref{rCmass} and geometric summation,
\begin{equation}\label{rCsummed}
 \sum_{n\ge2}\frac{\overline D_n}{U_n}\ll\frac{\log(2d)}d,
 \qquad
 \limsup_{X\to\infty}\sum_{n\ge2}\frac{\overline D_n}{U_n}
       \le\frac1{d-1}\quad\text{under (EH)} .
\end{equation}
Indeed the unconditional majorant is
$O(\log(2E_n)/E_n)$ at level $n$, a summable series for fixed
$d$. Its sum is $O(\log(2d)/d)$ by differentiating the geometric
series. Under (EH) the limit at each fixed level is $1/E_n$,
so dominated convergence gives the second assertion.

\begin{lemma}[Level two in degrees three and four]\label{rCsmall}
For $d=3$ the extra multiplicity in $D_2$ is $o(H)$ on average:
\[
 \frac1{\pi(X)}\sum_{s\le X\ {\rm prime}}\sum_{q\le X}
 (v_q(X^3+s)-1)_+\log q=o(H).
\]
For $d=4$, uniformly for $2\le Z\le X$, all but
$O(X^{0.95}\log X)$ integer shifts with $D_2(s;Z)\le(3/2)H$
have a prime $q>Z$ of odd order in $X^4+s$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{rCsmall}]
For $N=X^3$, Corollary~\ref{rCsmoothtranslate} gives the
stronger bound $O(1)$ for the mean extra multiplicity.

In degree four the absence of the prime in question implies
$X^4+s=m y^2$ with the squarefree kernel
$m\le\exp D_2(s;Z)\le X^{3/2}$.
For every $m$ there is at most one $y$ since
\[
 0<y-X^2/\sqrt m\le 1/(2X\sqrt m).
\]
Discarding $m\le X^{0.95}$ is harmless. For $m\asymp M$ in the
remaining range, the second derivative test gives
\[
 \left|\sum_{m\asymp M}e(u X^2/\sqrt m)\right|
 \ll X M^{-1/4}\sqrt u+M^{5/4}/(X\sqrt u).
\]
Erd\H os--Tur\'an with cutoff $J=\lfloor\sqrt M/X^{0.1}\rfloor$
bounds the number of possibilities in the block by
\[
 \ll 1+M/J+X M^{-1/4}\sqrt J+M^{5/4}/X\ll X^{0.95}.
\]
Summing over the blocks proves the result.
\end{proof}

\subsection{Proof of the uniform theorem}
\begin{proof}[Proof of Theorem~\ref{rCmain}]
Suppose first $d\ge3$. Let $J_n(s,h)$ be the log weight of available primes.
In Lemma~\ref{lem:cost} take $\lambda=1$ and let $\mathcal E$
consist of the small prime divisors and the available primes.
For rational $abc$ this gives
\begin{equation}\label{rCabc}
 D_n(s)+J_n(s,h)\ge
       (E_n-\rho_d(E_n/d+1)-o(E_n))H ,
\end{equation}
where $\rho_d=d/(d-1)$ for $d=3,5$ and $\rho_d=2$ otherwise,
since $h/(h-1)\le\rho_d$. Under (S), for $(d,6)=1$, the
corresponding bound is $(\gamma E_n-1-o(E_n))H$.

For all sufficiently large $d$ the right sides in their respective
ranges exceed $(\gamma/2) U_n$ for every $n\ge2$. Requiring
$D_n(s)\le(\gamma/4)U_n$ simultaneously costs a fraction
$O((\log d)/d)$ by \eqref{rCsummed}, or at most $O(1/d)$ in the
limsup under (EH). Removing $s\le d$ is negligible.
Lemma~\ref{rCpack} with $\tau=\gamma/4$ proves the large-degree claims.

Now use (EH) and rational $abc$ for any fixed $d\ge3$.
Let $n_0=3$ for $d=3,4$ and $n_0=2$ otherwise. For $n\ge n_0$
put $b_n=E_n-\rho_d(E_n/d+1)$ and require
$D_n(s)\le0.99 b_nH$. The fraction lost has limsup at most
\[
 \frac1{0.99}\sum_{n\ge n_0}\frac1{b_n}
 \le\frac1{0.99}\frac d{(d-1)b_{n_0}},
\]
by the fixed-$D$ part and the uniform tail bound of
Lemma~\ref{rCmass}. Before division by $0.99$, the last bound
is $1/2$, $2/9$, $1/2$, and at most $3/5$ for $d=3,4,5$
and $d\ge6$, respectively. On the retained shifts
\eqref{rCabc} supplies at least a fixed positive multiple of $U_n$.

In degree three also require the full small-prime weight at level
two to be $\le 2.9H$, at additional cost at most $1/2.9+o(1)$
by Lemma~\ref{rCsmall} and (EH). Some $q>X$ then divides $A_2(s)$
and its order is at most two since $q^3>X^3+X$.
In degree four require $D_2(s)\le(3/2)H$ at cost at most
$2/3+o(1)$ and use the second assertion of Lemma~\ref{rCsmall}.
A single such prime has weight at least $H$. In all cases a positive
proportion survives and Lemma~\ref{rCpack} applies.

Finally take $d=2$ and assume (EH) and (V).
Write $b_n(s)=D_n(s)/U_n$. We claim
\[
 \overline{\min(b_2,b_3)}\ge 1/250
\]
for large $X$.
Indeed $0\le b_j\le1+O(1/H)$, so it suffices to bound their
average product from below. Keep distinct primes $q,r\le X^{1/5}$
coprime to $P_1P_2$ in that product. The two divisibilities impose
one reduced class modulo $qr\le X^{2/5}$. By the classical
Bombieri--Vinogradov theorem the sum of the maximum counting errors
through this range is $O(X/H^5)$. Each modulus occurs at most
twice, with weight at most $H^2$. By Mertens' estimate each prime
sum $\sum(\log q)/(q-1)$ is $H/5+O(\log H)$ after exclusion,
as one sees by splitting the excluded primes at $H^2$.
The diagonal sum of squares is bounded, so the average product is
at least $(H/5)^2/(2H\cdot4H)-o(1)=1/200-o(1)$.
Since $\min(b_2,b_3)\ge b_2b_3/(1+O(1/H))$, the claim follows.

The pointwise bound
$\sup_{n\ge2}b_n\le\sum_{n\ge2} b_n-\min(b_2,b_3)$ now saves
a fixed amount. By \eqref{rCsummed}, the average of
$\sup_{n\ge2}b_n(s)$ is at most $1-1/250+o(1)$.
Choose a fixed $N_0$ above the threshold of Lemma~\ref{rCbinary}
such that the fraction failing $b_n(s)\le 0.2$ for any $n>N_0$
is below $10^{-4}$ by the uniform tail in Lemma~\ref{rCmass}.
Requiring also $\sup b_n\le0.999$ leaves a positive fraction by
Markov's inequality. Apply Lemma~\ref{rCbinary} on the finite
range with $\eta=10^{-4}$ and on the infinite tail. Discarding
its finite-range exceptions and $s=2$ still leaves a positive
fraction with available prime weight at least $10^{-4}U_n$
at every level. Lemma~\ref{rCpack} proves the assertion.
\end{proof}

\subsection{Prime shifts for almost all coefficients}

\begin{theorem}[An exceptional set of coefficients]\label{thm:almost}
Fix $d\ge3$ and assume rational $abc$, or take $d=2$ and assume
\textup{(V)}. For all but
$O_d(X(\log\log X)^2/\log X)$ integers $c\in[X,2X]$,
\[
 R_d(c)\gg_d\pi(c).
\]
Only prime shifts are needed. This statement uses no
Elliott--Halberstam hypothesis.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:almost}]
Here $X$ denotes the lower end of the coefficient interval.
Restrict the shifts to primes $s\le X$, and put $H=\log X$,
$U_n=E_nH$. For each $c$ write
\[
 M_n(c)=\frac1{\pi(X)}\sum_{s\le X\ {\rm prime}}
         \sum_{q\le X,\ q\mid P_{n-1}(c)^d+s}\log q .
\]
We write $\mathbb E_c$ for the uniform mean on the coefficient
interval. We first show, uniformly for $n\ge2$, that
\begin{equation}\label{eq:meansavg}
 \mathbb E_c |M_n(c)-H|\ll E_n\log H.
\end{equation}
The polynomial $P_{n-1}(T)^d$ is monic of degree $E_n$.
For every prime $q\le X$ any residue of its negative therefore
occurs for at most $E_n(2+X/q)$ integers $c$ in the interval.
For $a\bmod q$ put $e_q(a)=\pi(X;q,a)-\pi(X)/q$, including
$a=0$. Since $\sum_a|e_q(a)|\le2\pi(X)$, the ranges
$q\le H^8$ and $X/H^8<q\le X$ contribute together
$O(E_n\log H)$ to the mean absolute discrepancy from
$\sum_{q\le X}(\log q)/q=H+O(1)$ by Mertens' estimate.

For a block $Q<q\le2Q$ in the intervening range, Cauchy--Schwarz
and the residue bound give a contribution at most
\[
 \ll \frac{E_nH}{\pi(X)}
 \left(\sum_{Q<q\le2Q}\frac1q\right)^{1/2}
 \left(\sum_{Q<q\le2Q}\sum_{a\bmod q}|e_q(a)|^2\right)^{1/2}.
\]
For $S(t)=\sum_{s\le X\ {\rm prime}}e(st)$, orthogonality gives
$\sum_a|e_q(a)|^2=q^{-1}\sum_{j=1}^{q-1}|S(j/q)|^2$.
These reduced fractions are spaced by at least $1/(4Q^2)$
on the circle. On each disjoint interval of that length centered
at a fraction, the central value of $|S|^2$ is at most its average
plus the integral of $2|SS'|$. Summing and applying Parseval and
Cauchy--Schwarz gives
\[
 \sum_{Q<q\le2Q}\sum_{j=1}^{q-1}|S(j/q)|^2
 \le (4Q^2+4\pi X)\pi(X).
\]
Thus a block costs $O(E_n H^{3/2}(Q^{-1/2}+(Q/X)^{1/2}))$.
Summing over dyadic blocks, truncating the last if necessary,
proves \eqref{eq:meansavg}.

Sum \eqref{eq:meansavg} divided by $U_n$ through
$J=\lceil2\log_d H\rceil$. Above $J$ use
Lemma~\ref{rCmass}, since
$X^{E_n}\le P_{n-1}(c)^d\le(4X)^{E_n}$. More precisely, apply
the lemma with $D=\log(P_{n-1}(c)^d)/H=E_n(1+O(1/H))$.
It follows that
\[
 \mathbb E_c\sum_{n\ge2}\frac{|M_n(c)-H|}{U_n}
 \ll_d \frac{(\log H)^2}H+
 \sum_{n>J}\frac{\log(2E_n)}{E_n}
 \ll_d \frac{(\log H)^2}H .
\]
Outside the stated exceptional set the sum is at most any
prescribed fixed $\epsilon_d>0$ by Markov's inequality.

For these coefficients repeat the selection in
Theorem~\ref{rCmain} with threshold $X$ on the primes and
$\log c=H+O(1)$. We give the changes to the losses.
For $d\ge3$, $\inf_{n\ge n_0} b_n/E_n>0$, so replacing $H$ by
$M_n(c)$ in the sum of the bounds for discarded fractions costs
$O_d(\epsilon_d)$. In degree three the extra multiplicity
estimate applies to $N=c^3$ by Corollary~\ref{rCsmoothtranslate}.
One must also remove the shifts for which $q^3\mid c^3+s$
with $q>X$. Then $c^3+s=mq^3$ with
$1\le m<8+X^{-2}$, hence $m\le8$. For a fixed $m$ the gap between
successive values of $mq^3$ with $q>X$ exceeds $3X^2>X$.
At most one such value lies in $(c^3,c^3+X]$ for each $m$.
The loss is at most $8/\pi(X)=o(1)$.
In degree four the second derivative estimates of
Lemma~\ref{rCsmall} are unchanged up to absolute factors when
$c^2$ replaces $X^2$, as $c\asymp X$. The level-two losses therefore
increase by at most $O_d(\epsilon_d)+o(1)$ as well.
In degree two the overlap lower bound $1/250$ holds uniformly
because $\log(P_1P_2)=O(H)$ and Bombieri--Vinogradov takes the
maximum over reduced classes. The average supremum is now at most
$1-1/250+\epsilon_2$, and the same tail cutoff works after enlargement
by Lemma~\ref{rCmass}. The simple-prime estimates of
Lemma~\ref{rCbinary} hold for the subset $s\le X\le c$,
with $O_{N_0,\eta}(X^{1-\eta/8})$ exceptions on the fixed range.

Choosing $\epsilon_d$ sufficiently small preserves the positive
proportion in each case. All collision estimates in
Lemma~\ref{rCpack} use only $s,t\le X$, $\log c\asymp H$
and $q>X$, so the selected family has size $\gg_d\pi(X)$.
Since $\pi(c)\asymp\pi(X)$, this proves the theorem.
\end{proof}

\subsection{Integer shifts without a distribution conjecture for primes}
\begin{theorem}[Exponents from three height inputs]\label{rCtheta}
For each row of the table take the indicated degree and input.
Let $\vartheta(T)\in(1/2,1)$ be the unique root of
\[
 \vartheta-\tfrac12+(T^{-1}-\tfrac12)\log\vartheta=0.
\]
Then for every fixed $0<\theta<\vartheta(T)$ and all sufficiently
large integers $c$ one has $R_d(c)\gg_{d,\theta}c^\theta$.
Here $w$ is $p/(p-1)$ for the least prime factor $p$ of $d$.
\[
\begin{array}{llc}
\toprule
\text{Input}&\text{Degree}&T\\
\midrule
\text{(V)}&d\ge2&1/(d-1)\\
abc&d=3&5/6\\
abc&d=4&8/9\\
abc&d\ge5&d/((d-1)(d-2w))\\
\text{(S)}&d\ge25,\ (d,6)=1&d/((d-1)(\gamma d-1))\\
\bottomrule
\end{array}
\]
In particular under (V) the threshold $\theta_d=\vartheta(1/(d-1))$
solves $\theta_d-1/2+(d-3/2)\log\theta_d=0$, with
$\theta_2=0.68741126\ldots$ and $\theta_3=0.81213431\ldots$.
Under rational $abc$ one may take $\theta=0.725$ for $d=3$,
$0.712$ for $d=4$ and $0.78$ for all $d\ge5$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{rCtheta}]
In each case $0<T<2$. In the fourth row use $T=1/2$ at $d=5$
and $T\le d/((d-1)(d-4))\le3/5$ thereafter. In the last row
$T$ decreases and is below $1.75$ at $d=25$.
The defining function increases and changes sign on $(1/2,1)$.
It suffices to prove the bound for $1/2<\theta<\vartheta(T)$.
The numerical brackets follow by substitution, for instance using
$-\log u=2\sum_{j=0}^{19}v^{2j+1}/(2j+1)+R$ with
$v=(1-u)/(1+u)$ and $0<R\le 2v^{41}/(41(1-v^2))$.

\smallskip\noindent\emph{Mean on the eligible shifts.}
Set $Y=X^\theta$, $\alpha=-\log\theta$, and let $\mathcal U$
consist of the integers $1\le s\le X$ having a prime factor above $Y$.
This factor is unique and simple, and
\[
 |\mathcal U|=\sum_{Y<q\le X}\lfloor X/q\rfloor
                =(\alpha+o(1))X .
\]
Here we deliberately allow composite shifts.
For $2\le Z\le X$, elementary counting gives
\[
 \sum_{s\le X} D_n(s;Z)\le X(\log Z+O(1))
\]
at every level. For any fixed $n\ge2$ we improve this on $\mathcal U$:
\begin{equation}\label{rCsmooth}
 \sum_{s\in\mathcal U} D_n(s;Y)
 \le \big(\theta-(1-\alpha)/2+o(1)\big)XH .
\end{equation}
Indeed the complementary shifts are precisely the $Y$-smooth integers.
For each prime $q\le Q=X^{1/2}/H^{10}$ with $q\nmid P_{n-1}$ the
condition $q\mid A_n(s)$ specifies one reduced class.
By Harper~\cite[Theorem~1, second estimate]{Harper}, the sum of the maximum errors up to $Q$ on these
classes, from the smooth count coprime to $q$ divided by $q-1$, is
$O(X/H^3)$. Indeed the smooth count is $\asymp X$, its parameter
$\log X/\log Y$ is fixed and the second error there is
$O(\sqrt X Q H^{7/2})$. The smooth count coprime to $q$ is at least
$X-|\mathcal U|-X/q$. For fixed $n,d$, the exclusion of $q\mid P_{n-1}$
costs $O_{d,n}(\log H)$ in the sum of $(\log q)/(q-1)$ by the
split at $H^2$. The $X/q$ terms cost $O(X)$ in total.
Hence the complementary shifts contribute at least
$((1-\alpha)/2+o(1))XH$. Subtraction proves \eqref{rCsmooth}.

\smallskip\noindent\emph{Weight thresholds.}
Write $J_n(s,h;Z)$ for the logarithmic weight of distinct primes
$q>Z$ with $h\nmid v_q(A_n(s))$, where $h\mid d$ is prime.
We give positive numbers $a_n$ with
\[
 \sum_{n\ge2}a_n^{-1}\le T,\qquad \inf_{n\ge2}a_n/E_n>0.
\]
For $Z=Y$ or $X$ the relevant threshold on $D_n(s;Z)$ is
$(1-3\eta)a_n H$, with $0<\eta<1/10$ fixed.

Under (V) put $a_n=E_n$. At all levels $2\le n\le N_0$ for
any fixed $N_0$, Lemma~\ref{rCbinary} gives
$D_n(s;Y)+J_n(s,h;Y)\ge(1-\eta)a_nH$
outside $o(X)$ shifts, simultaneously for all $h$.
For sufficiently large $n$ the same lemma gives
$D_n(s;X)+J_n(s,h;X)\ge0.4U_n$ without exceptions.

Under $abc$ put $a_n=E_n-w(E_n/d+1)$, except that
$a_2=3$ for $d=3$ and $a_2=3/2$ for $d=4$.
Under (S) put $a_n=\gamma E_n-1$.
Outside the two special level-two cases, the proof of
Lemma~\ref{lem:cost} gives, uniformly in $n$,
\begin{equation}\label{eq:shiftwitness}
 D_n(s;Z)+J_n(s,h;Z)\ge(a_n-o(E_n))H .
\end{equation}
For $abc$ take the set of primes counted on the left in the
radical bound for $A_n(s)/g$. All orders of $A_n(s)$ outside
this set are multiples of $h$, and dividing by $g$ only removes
prime factors from its radical. For (S) one must also cover the
primes of $g=\gcd(P_{n-1}^d,s)$. If $q\mid g$ and $q>Z$ then
$q>\sqrt X$, so $v_q(s)=1$ and $v_q(A_n(s))=1$. Such a prime
is already counted in $J_n(s,h;Z)$.

From the first unmodified level $j$ on, $a_{n+1}\ge da_n$ and
$\sum_{n\ge j}a_n^{-1}\le d/((d-1)a_j)$. For $d=3,4$ under
$abc$ these tail bounds are $1/2,2/9$ respectively, to which
one adds $1/3,2/3$ from level two. This proves the two claims
about $a_n$ in all rows.

For the special level-two cases under $abc$ suppose
$D_2(s;Y)<(1-3\eta)a_2 H$. In degree four
Lemma~\ref{rCsmall} supplies the required odd-order prime above $Y$
outside $o(X)$ shifts. In degree three the elementary estimate
\[
 \sum_{s\le X}\sum_{q\le Y}(v_q(X^3+s)-1)_+\log q
 \le\sum_{\substack{q\le Y,\ j\ge2\\q^j\le X^3+X}}
      (X/q^j+1)\log q\ll X+YH
\]
follows from convergence of $\sum_{q,j\ge2}(\log q)/q^j$ and
the bound $\log(X^3+X)$ per prime for the unit terms.
Thus outside $o(X)$ shifts the extra weight is below $\eta H$.
Some $q>Y$ divides $X^3+s$ because the full weight up to $Y$
is below $3H$. For $Y<q\le X$ the divisibility $q^3\mid X^3+s$
excludes at most one shift per prime, hence $o(X)$ in total.
For $q>X$ the cube exceeds $X^3+X$. A remaining prime therefore
has order one or two, as required.

\smallskip\noindent\emph{Summation and simultaneous selection.}
Choose a fixed $\kappa>0$ so that for sufficiently large $n,X$
in each case
$D_n(s;X)+J_n(s,h;X)\ge 2\kappa U_n$. This follows from
the preceding bounds and $\inf_n a_n/E_n>0$.
The inequality defining $\theta$ says
$T(\theta-(1-\alpha)/2)<\alpha$. Choose $\eta$ sufficiently
small and then $N_0$ sufficiently large that
\[
 \frac{\theta-(1-\alpha)/2}{1-3\eta}
 \sum_{n=2}^{N_0}\frac1{a_n}
 +\kappa^{-1}\sum_{n>N_0}\frac1{E_n}<\alpha .
\]
Discard shifts in $\mathcal U$ with
$D_n(s;Y)\ge(1-3\eta)a_n H$ for some $2\le n\le N_0$
or $D_n(s;X)\ge\kappa U_n$ for some $n>N_0$.
By \eqref{rCsmooth} on the fixed range and the elementary mean
on the tail, the number discarded is at most $X$ times the last
left side plus $o(X)$. After also removing the exceptional shifts
above, a positive proportion of all shifts remains.
For each bounded pair $m<n\le N_0$, the primes above $Y$
common to the same shift at these levels divide $P_n-P_m$.
There are $O_{d,N_0,\theta}(1)$ such primes, each capturing at most
$1+X/Y$ shifts. Delete those shifts. For $n>N_0$, take $N_0$
large enough at the outset that \eqref{rCcross} costs at most
$\kappa U_n/2$ for $t=s$.

For each survivor and each $h\mid d$ prime, every initial level
now has a witness above $Y$ avoiding earlier levels of that tree.
At level one use the unique prime above $Y$ in the shift.
On the tail the available weight above $X$ after avoiding earlier
levels of the same tree is at least $\kappa U_n/2$.
Sample independently with probability $\rho Y/X$ for small fixed
$\rho>0$. For each of the first $N_0$ levels choose one witness
per prime $h\mid d$. Conditional on retention, the chance that one of these
witnesses hits another retained shift at the same or an earlier level
is $O_d(N_0^2\rho)$, since each level has at most $1+X/Y$ competitors
per prime. For later levels the disjoint-set argument of
Lemma~\ref{rCpack} applies with $\tau=\kappa$. Its proof after
the first-level test only uses distinct integer shifts and primes
above $X$. The failure probability is bounded by the same summable
majorant at $\rho$, since the sampling probability is at most $\rho$.
The combined probability is below $1/2$ for $\rho$ small enough.
Deleting failed shifts leaves $\gg_{d,\theta}Y$ shifts in expectation.
The level-one witnesses are distinct simple prime factors unramified
in $K$ that avoid every other selected shift. Lemma~\ref{lem:witness} now gives the asserted product.
\end{proof}

\section{Code and reproducibility}
The Zenodo supplement contains code and outputs~\cite{data}, \href{https://doi.org/10.5281/zenodo.25250981}{doi:10.5281/zenodo.25250981}.
Theorems~\ref{thm:slow}, \ref{thm:quadreduce},
\ref{rCmain}, \ref{thm:almost} and~\ref{rCtheta} and Corollary~\ref{rCsmoothtranslate}
require no executable calculation. All commands below are relative to the root of the archive.
They use Python 3 with assertions enabled and a C++17 compiler.
\begin{quote}\small
\verb|g++ -O3 -std=c++17 XIIIb/checks/forest.cpp -o forest|\\
\verb|./forest|\\
\verb|python3 XIIIb/checks/forest_density.py|
\end{quote}
The first program implements Theorem~\ref{thm:64}. The function
\verb|prime| uses trial division and \verb|power| performs modular
exponentiation by repeated squaring. The main routine constructs
the character matrix and eliminates one column at a time.
Products modulo $q$ use unsigned 64-bit integers and $q<2\cdot10^8$.
In elimination, each entry starts below $1009$ and receives at
most $3520$ increments of size at most $1008^2$. The bound
$3521\cdot1009^2<2^{32}$ justifies deferred reduction. The
checksum deliberately uses reduction modulo $2^{64}$. The
certificate is the nonzero determinant. Compare the output with
\path{XIIIb/checks/forest.txt}.

The optional Python calculation uses integer upper rounding to check the bound of
Corollary~\ref{cor:tiny} and checks the rational majorant
$1471420155251/25630214400000$ in
Corollary~\ref{cor:explicitforest}. The expected output is in
\path{XIIIb/checks/forest_density.txt}. This second computation
verifies the numerical inequality alone. Its all-depth
interpretation still requires the explicit height estimate.

An optional independent implementation,
\path{XIIIb/checks/forest_gpu.py}, uses NumPy, CuPy and an
NVIDIA CUDA device. Its \verb|make| kernel constructs the rows
and \verb|step| reduces each matrix update immediately. The saved
run in \path{XIIIb/checks/forest_gpu.txt} uses CuPy 14.2.0.
The hardware line may vary. The rank, swap count, determinant
and diagnostic checksum should agree with the CPU calculation.

\section{Conclusions}
The selection argument controls the interaction between different
targets by summing the costs of shared primes over all ordered pairs.
The congruence method gives a separate unconditional construction at
growing depth. For the explicit example the matrix only certifies
the first $64$ levels. Passing to every level uses the inequality
stated in Corollary~\ref{cor:explicitforest}.

Theorem~\ref{rCmain} gives the optimal order $\pi(c)$ for integer
shifts under rational $abc$ in all sufficiently large fixed degrees.
Its relative lower bound tends to one as $d$ tends to infinity.
For a given fixed $d$ this leaves open whether $R_d(c)/\pi(c)$
tends to one. Theorem~\ref{thm:almost} obtains the optimal order in small degrees
outside an exceptional set of coefficients. Theorem~\ref{rCtheta}
gives a bound for every sufficiently large coefficient, including
degree two, without any distribution conjecture for primes.
For rational shifts of bounded height the counting obstruction is
the same. Theorem~\ref{thm:rat} attains that order in its
range. In a different direction, Theorem~\ref{thm:prescribed}
removes the need to compute character matrices for fixed shifts
and sufficiently large coefficients at any fixed depth.
Lemma~\ref{lem:analytic} obtains the numerical probability bound
by inequalities alone. Theorems~\ref{thm:slow} and~\ref{thm:quadreduce} separate
the initial levels from the tail. In degree two the second
level can genuinely fail along an infinite Pell sequence.
The certificate at the particular
coefficient $257$ still depends on the determinant.
\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.

\end{document}